\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp compression and rigidity of ternary Boolean costs at treewidth two},pdfauthor={Robert Barritz},pdfsubject={Candidate manuscript, edition 7, 20 October 2026}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\B}{\{0,1\}}
\newcommand{\Wh}{\mathcal W}
\newcommand{\Ug}{\mathcal U}
\newcommand{\Ep}{\mathcal E}
\newcommand{\tw}{\operatorname{tw}}
\newcommand{\pos}[1]{\left(#1\right)_{+}}
\newcommand{\xor}{\mathbin{\oplus}}

\title{Sharp compression and rigidity of ternary Boolean costs\\
\large Exact nonnegative representations at treewidth two}
\author{Robert Barritz\\[0.3em]\small Prepared with substantive AI assistance}
\date{Candidate manuscript, edition 7, 20 October 2026\\[0.4em]
\small DOI: \href{https://doi.org/10.5281/zenodo.23502624}{10.5281/zenodo.23502624}}
\begin{document}
\maketitle
\begin{abstract}
A finite Boolean network with nonnegative unary and pair costs defines a
response on three boundary variables by minimizing over its hidden variables.
We prove that every such response of ordinary treewidth at most two has an
exact representation of the same width with at most three hidden bits and
nine pair scopes. All eight absolute values are preserved. For rational
source cells the output can use any rational additive grid containing the response
values, with every cell between zero and their maximum. Compatible boundary
pairs admit a sharper one-hidden-bit, five-scope replacement. Six strict
alternating face inequalities force at least three hidden bits and nine
scopes, even against signed-real competitors of the same width. At exactly
nine genuine scopes the original graph, after isolated hidden vertices are
removed, must be a three-hidden Sun. Its preferred-row optimizers are unique
and form a labelled claw, also for finite signed real cells. The proofs use
interface replacement, disagreement exchange and integral flow allocation;
they do not require a graph census or a catalogue of optimization
certificates. An exact algorithm combines separator dynamic programming on a
supplied width-two decomposition with the constant-size constructor.
\end{abstract}

\noindent\textbf{Status.} These are AI-assisted candidate results that have
not met AIM-R's established-status threshold. Written proofs and exact
software checks are supplied; scoped AI reviews of their components have
been completed. No human mathematician has examined this work. The author
has read it as a non-specialist; this reading is not mathematical verification.
No completed proof-assistant formalization exists. Edition-specific review
coverage is recorded in the supporting Verification and Reproducibility
Report, which separates these forms of evidence.
See Section~\ref{sec:assurance} for scope and assurance, including
Section~\ref{sec:ai-assistance} on AI assistance and the human role.

\tableofcontents

\section{Introduction and model}
Eliminating hidden variables gives an exact boundary cost, but usually
destroys a pairwise description. We ask how small a pairwise replacement can
be when the original interaction graph has treewidth at most two. The
boundary has three Boolean variables. A useful replacement should preserve
each boundary value, retain nonnegative primitive costs, and permit use on
a prescribed separator without increasing the width.

The sharp general answer is three hidden bits and nine pair scopes. A
compatible boundary pair permits one hidden bit and five scopes. Strict
alternating face inequalities detect when the general bounds are necessary.
At the scope minimum there is also an equality-graph theorem: the original
graph itself must be a Sun. Thus existence of a small equivalent network
and classification of a minimum presentation are separate conclusions.

The intended reader knows elementary Boolean functions, tree decompositions
and finite network flows. The local identities and allocation arguments are
derived below; no classification of ternary responses is assumed. New terms
describe specific tables, chosen minimizers or graphs, and are defined where
those objects first enter the argument.

\subsection{Conventions}
Let $G$ be a finite simple graph with three distinct ordered boundary
vertices $a,b,c$. All remaining vertices are hidden and Boolean. Initially
all costs are finite nonnegative rational numbers. The energy and response
are
\begin{equation}\label{eq:response}
 H(x)=\kappa+\sum_i U_i(x_i)+\sum_{ij\in E(G)}T_{ij}(x_i,x_j),
 \qquad F(a,b,c)=\min_{x_{V(G)\setminus\{a,b,c\}}}H(x).
\end{equation}
Here $\kappa$, both cells of each $U_i$, and all four cells of each $T_{ij}$
are nonnegative. Equality of responses includes the absolute constant;
we do not quotient by an additive offset. Lower-bound and rigidity
extensions to signed real costs are explicitly identified below.

A \emph{pair scope} is an unordered pair of distinct variables. Repeated
and reversed factors are aggregated before counting; a loop is unary.
Constants and unaries do not count as pair scopes. A displayed construction
may contain a zero or separable table. A scope is \emph{genuine} when its
aggregated table $T$ has
\[
 J(T)=T(1,1)-T(1,0)-T(0,1)+T(0,0)\ne0.
\]
Unless a raw input graph is expressly specified, the interaction graph has
the genuine scopes as edges. All treewidth assertions mean ordinary graph
treewidth; neither boundary cliquing nor a terminal-aware width is implicit.

\begin{lemma}[Nonnegative normalization]\label{foundation:normalization}
Aggregation, conversion of loops to unaries, and removal of separable pair
tables preserve the absolute response without adding a genuine scope or a
hidden variable. These operations preserve nonnegativity and any common
additive grid of the primitive cells.
\end{lemma}
\begin{proof}
Aggregation and diagonal restriction for loops are immediate. If $J(T)=0$,
write $r(i)=\min_jT(i,j)$ and $s(j)=T(i,j)-r(i)$. The latter is independent
of $i$, since the two rows differ by a constant. Both $r,s$ are nonnegative
and $T(i,j)=r(i)+s(j)$. Replace $T$ by these unaries. All operations are sums,
differences and minima of grid values, so they preserve the grid.
\end{proof}

\begin{definition}[Compatible one-star classes]\label{def:hub}
For $h\in\{a,b,c\}$, let $\Wh_h$ consist of responses with one hidden bit
$z$, three nonnegative arms $T_{az},T_{bz},T_{cz}$, and at most the two
nonnegative visible pair tables incident with $h$. Unaries and constants
are allowed and can be packed nonnegatively into these tables. For example
\[
 F\in\Wh_c\quad\Longleftrightarrow\quad
 F=\min_z\{T_{az}+T_{bz}+T_{cz}\}+T_{ac}+T_{bc}.
\]
Redundant arms or a redundant hidden bit are permitted.
\end{definition}

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(170,148)(-5,-12)
\qbezier(80,120)(95,97.5)(110,75)
\qbezier(80,120)(65,97.5)(50,75)
\qbezier(15,5)(47.5,15)(80,25)
\qbezier(15,5)(32.5,40)(50,75)
\qbezier(145,5)(112.5,15)(80,25)
\qbezier(145,5)(127.5,40)(110,75)
\qbezier(80,25)(95,50)(110,75)
\qbezier(110,75)(80,75)(50,75)
\qbezier(50,75)(65,50)(80,25)
\put(80,120){\circle*{5}}\put(15,5){\circle*{5}}\put(145,5){\circle*{5}}
\put(80,25){\circle*{5}}\put(110,75){\circle*{5}}\put(50,75){\circle*{5}}
\put(80,130){\makebox(0,0){$x_a$}}
\put(7,-5){\makebox(0,0){$x_b$}}\put(153,-5){\makebox(0,0){$x_c$}}
\put(80,13){\makebox(0,0){$z_a$}}
\put(123,76){\makebox(0,0){$z_b$}}\put(37,76){\makebox(0,0){$z_c$}}
\end{picture}
\caption{The literal Sun, the standard graph-theoretic 3-sun.
Hidden vertices $z_a,z_b,z_c$ form a triangle;
boundary $x_i$ is adjacent to the two hidden vertices other than $z_i$.
The nine-scope rigidity theorem identifies this original graph.
In the notation of Section~\ref{dc:section},
$(x_a,x_b,x_c)=(a,b,c)$ and $(z_a,z_b,z_c)=(w,u,v)$.}
\label{fig:sun}
\end{figure}

\paragraph{Notation guide.}
\begin{center}
\begin{tabular}{@{}p{0.24\linewidth}p{0.70\linewidth}@{}}
\toprule
Symbols & Meaning and location \\
\midrule
$a,b,c$ & Ordered boundary vertices; $u,v,w,z$ are local hidden-vertex labels. \\
$E,O$ & Even and odd boundary rows in Section~\ref{dc:section}; $E(G)$ denotes graph edges. \\
$p,x,y,z$ & Even response values, in ordinary binary row order, in \eqref{dc:target}. \\
$q,r,s,t$ & Odd response values in the earlier table notation; these are $U_c,U_b,U_a,t$ in \eqref{dc:target}. \\
$\xi,\eta$ & Boundary assignment rows in \eqref{dc:neighbor}. \\
$L,M,Q,K,D$ & Auxiliary quantities with local definitions; in particular, $L$ and $K$ are input-size parameters in Section~\ref{alg:section}. \\
\bottomrule
\end{tabular}
\end{center}

\subsection{The statements and their proof architecture}
The sharp compression theorem is Theorem~\ref{dc:main}. Its rational-grid
conclusion uses the observable values rather than a chosen source's finer
primitive grid. If $F\ne0$, its coarsest positive rational generator is the
rational greatest common divisor of the eight values. When $F=0$ there is
no positive coarsest generator; the zero construction applies on every grid.
Theorem~\ref{rg:main} classifies every strict presentation with nine genuine
scopes. Theorem~\ref{rg:claw} supplies its signed-real optimizer consequence.

The following interface result is both independently useful and a
proof-internal finite reduction. Its six-hidden-bit ceiling is an
intermediate bound, superseded by Theorem~\ref{dc:main}.
\begin{theorem}[Prescribed interfaces and a finite kernel]\label{thm:main}
\label{foundation:protected-pair}\label{foundation:kernel}
For the model \eqref{eq:response}:
\begin{enumerate}
\item If $\tw(G+ab)\le2$, then $F\in\Wh_a\cup\Wh_b$. Conversely every
response in this union has a width-two realization with $a,b$ in one bag.
\item If $\tw(G+ac+bc)\le2$, then $F\in\Wh_c$, and conversely every
response in $\Wh_c$ has such a realization.
\item If $\tw(G)\le2$, a direct interface construction uses at most six
hidden bits and fifteen pair tables, or four hidden bits and eleven tables
when its central triangle contains a boundary vertex. If a chosen
width-two completion contains a visible pair, one hidden bit and five
tables suffice.
\end{enumerate}
\end{theorem}

The proof has three parts, which can be read with different aims in mind.
For exact synthesis, Sections~2--7 prove the interface theorem and
Section~\ref{dc:section} sharpens it to Theorem~\ref{dc:main}.
For minimum resources and the original equality graph, read
Sections~\ref{rg:section-lower}--\ref{rg:section-claw}, using the
protected-pair theorem as their interface input.
For the algorithm, Section~\ref{alg:section} first computes the eight
response values and then invokes the fixed-size constructor.

The strict synthesis branch has two different operations:
\[
 F \ \xrightarrow{\text{retain four even optimizers}}\
 G\geq F,\quad G|_E=F|_E
 \ \xrightarrow{\text{capacity and integral flow from }F}\
 F_{\rm Sun}=F.
\]
Here $E=\{000,011,101,110\}$. The first operation makes the graph
simple enough to analyze. The second restores all four odd values
while retaining nonnegative cells and the observable grid.
The nonswitching branch instead decomposes directly into two independent
stars. The lower bound and equality graph are proved separately.

\begin{lemma}[Cell cap]\label{foundation:cap}
For a nonnegative realization of a response $F$ with $M=\max F$, replacing
each primitive cell above $M$ by $M$ preserves $F$ and its graph template.
The cap preserves an additive grid containing $M$.
\end{lemma}
\begin{proof}
Every optimal full assignment at a boundary row has total at most $M$,
so none of its cells exceeds $M$. It remains unchanged. Any other full
assignment either is unchanged or has a capped cell equal to $M$, so its
new nonnegative total is at least $M\ge F$ at that row. Both inequalities
give equality. This includes $M=0$ and nullary or unary factors.
\end{proof}

\subsection{Relation to earlier work}
Pointwise hidden minimization is established quadratization language:
Boros and Gruber~\cite[Section~2, Eq.~(3)]{boros-gruber} require equality
at every visible assignment. Auxiliary-variable lower bounds are also
central in quadratization: Boros, Crama and Rodr\'iguez-Heck~\cite{boros-crama-rodriguez-heck}
establish such bounds for several structured pseudo-Boolean families.
Their definition allows arbitrary quadratic interaction graphs, whereas
our hidden-count lower bound concerns a fixed ternary response and
competitor presentations constrained to treewidth at most two.
Exact projection over nonnegative rational
costs also appears in valued constraints. Cohen, Cooper and
Jeavons~\cite[Definitions~6--7]{cohen-cooper-jeavons} distinguish exact
expressibility from cost-equivalence. Nonnegative pairwise decomposition
is studied by Favier et al.~\cite[Definition~3]{favier-et-al}. Neither
pointwise equality nor primitive nonnegativity alone is a new framework here.

Cohen, Jeavons and \v{Z}ivn\'y~\cite[Theorem~28]{cohen-jeavons-zivny}
show that unrestricted binary finite-valued costs express all finite-valued
costs in their expressive-power closure. That closure allows a finite
additive constant (Section~3), unlike exact projection in their Definition~4.
Our absolute nonnegative baseline and graph/resource constraints therefore
remain substantive. See also the pseudo-Boolean survey of Boros and
Hammer~\cite{boros-hammer}.

Kolmogorov and Zabih~\cite[Theorem~5.3 and Section~5.1]{kolmogorov-zabih}
give the related ternary graph-cut representation and an auxiliary
construction. Earlier network-flow optimization of supermodular cubic
pseudo-Boolean functions is due to Billionnet and
Minoux~\cite{billionnet-minoux}. Our star proof keeps the allocation, compatible interface
and arithmetic accounting explicit. A bound on auxiliary count alone
does not supply the simultaneous width-two and five-scope guarantee.
Binary submodular expressibility at general arity is treated by
\v{Z}ivn\'y, Cohen and Jeavons~\cite{zivny-cohen-jeavons}.

Terminal mimicking networks already preserve numerical boundary behavior.
Chaudhuri et al.~\cite[Theorem~4]{chaudhuri-et-al} include bounded-width
directed and undirected networks; see also Khan et al.~\cite{khan-et-al}.
Separator composition is prior methodology. Cut tables are submodular,
whereas our pair tables may have either mixed sign. For example the
visible triangle $[a=b]+[b=c]+[c=a]$ has table
$(3,1,1,1,1,1,1,3)$ and positive conditional mixed differences on all
three pairs. No visible complementation makes all three pairs submodular,
since that would require three bits to differ on every pair. Cut-network
results therefore do not transfer to every input merely by renaming factors.

There is also exact overlap with tropical hidden-variable geometry. A
signed presentation with independent hidden stars has the form
\[
 F(x)=\alpha(x)+\sum_j\min(0,b_j+w_j\cdot x),
\]
where $\alpha$ is affine. After negation and quotienting by constants this
is precisely the tropical restricted-Boltzmann parameterization of
Cueto, Morton and Sturmfels~\cite[Section~2]{cueto-morton-sturmfels}.
Interacting hidden vertices in a Sun prevent that separation. The six
same-sign conditional-face regions and their cone-sum geometry are explicit
in Seigal and Mont\'ufar~\cite[Theorem~1.1 and Section~2.1]{seigal-montufar};
see also Sonthalia, Seigal and Mont\'ufar~\cite[Theorem~8]{sonthalia-et-al}.
We credit this geometry, rather than claim the six charts as new.

The contribution examined here is the conjunction of sharp ordinary-width-two
resources, compatible interfaces, absolute nonnegative synthesis, observable
grids and equality-graph rigidity. The cited results have not been shown
here to imply that conjunction. This bounded comparison is not a
literature-wide priority claim; the supporting report records the search
scope and attribution limits.

\section{Submodularity and four-witness inequalities}

For a binary table $T$ write
\[
 \Delta T=T_{00}+T_{11}-T_{01}-T_{10}.
\]
It is submodular when $\Delta T\leq0$. A ternary table is submodular
when both conditional faces of each coordinate pair are submodular.
These elementary square inequalities are equivalent to
$S(x)+S(y)\geq S(x\wedge y)+S(x\vee y)$: successive coordinate
increments prove the latter inequality, and a conditional square gives
the converse. An XOR change of Boolean labels will be called a
\emph{gauge}. Let $\Ug_g$ be the cone of nonnegative ternary tables
that become submodular after gauge $g\in\B^3$.

\begin{lemma}[Ternary star construction]\label{lem:star}\label{foundation:star}
Every nonnegative rational submodular ternary table is a nonnegative
three-arm one-hidden-bit star. Its arms can themselves be chosen
submodular. Conversely, every nonnegative three-arm star becomes a
submodular table after a gauge of its visible variables.
\end{lemma}
\begin{proof}
Let $S$ be submodular. Let $P$ be the affine function through its values at
$000$ and the three singleton vertices. Let $Q$ be the affine function
through its values at $111$ and the three doubletons. Diminishing
increments imply $P\geq S$ and $Q\geq S$ throughout the cube. For example,
the increment from $000$ in a coordinate is at least that coordinate's
increment after any other coordinates have been set to one; telescoping
gives $P\geq S$. The argument from $111$ downwards gives $Q\geq S$.
The four interpolation points of $P$ and those of $Q$ cover the cube, so
\begin{equation}\label{eq:planes}
 S(x)=\min\{P(x),Q(x)\}.
\end{equation}
Both affine functions are nonnegative on the cube. Any such function
$L(x)=k+\sum_i d_i x_i$ has the nonnegative decomposition
\[
 L(x)=m+\sum_{d_i\geq0}d_i x_i
               +\sum_{d_i<0}(-d_i)(1-x_i),
 \quad m=k+\sum_i\min(0,d_i)=\min_{\B^3}L\geq0.
\]
Use $z=0$ for $P$ and $z=1$ for $Q$, and put each branch constant $m$
into one arm. This produces three nonnegative tables. The coordinate
slopes of $P$ are at least those of $Q$, again by diminishing increments;
hence every arm has nonpositive mixed difference.

Conversely, flip each visible variable as necessary to make its arm
submodular. The sum is then submodular in all visible and hidden
coordinates. Partial minimization preserves submodularity: for minimizing
extensions $u_\xi,u_\zeta$ at boundary assignments $\xi,\zeta$, apply
the lattice inequality to $(\xi,u_\xi),(\zeta,u_\zeta)$ and bound its
meet and join by their boundary minima.
\end{proof}

For a small example, take $S(a,b,c)=\min(a+b+c,1)$.
Its two affine majorants in \eqref{eq:planes} are $P=a+b+c$ and $Q=1$.
In cell order $00,01,10,11$, choose
\[
 T_{az}=(0,1,1,1),\qquad
 T_{bz}=T_{cz}=(0,0,1,0).
\]
The two hidden branches are exactly $a+b+c$ and $1$.
This illustrates the branch-constant packing: the constant of $Q$
is placed in one arm, with no division among the arms.

The binary-relation majority argument is classical
\cite[Proposition~19]{cohen-jeavons-zivny}; its numerical form below uses
the nonnegative cells and retains the absolute baseline.
\begin{lemma}[Majority recombination]\label{lem:majority}
For every response \eqref{eq:response} and every boundary vertex $w$,
\[
 F(w)\leq\sum_{v:\,d_H(v,w)=1}F(v).
\]
\end{lemma}
\begin{proof}
Choose optimal full extensions at the three neighbors of $w$ and take
their coordinatewise majority. Its boundary is $w$. For a unary factor,
its majority cell occurs in at least two chosen extensions. For a binary
factor, the two sets of at least two indices realizing the majority bits
intersect, so its majority cell occurs in at least one extension.
Nonnegativity bounds that cell by the sum of the three cells. The same
is true for a nonnegative constant. Sum over the factors and minimize.
\end{proof}

We use lexicographic index $4a+2b+c$ and the notation
\begin{equation}\label{eq:bank}
 \begin{gathered}
 (F_0,F_3,F_5,F_6)=(p,x,y,z),\qquad
 (F_1,F_2,F_4,F_7)=(q,r,s,t),\\
 E_\Sigma=p+x+y+z,\qquad O_\Sigma=q+r+s+t.
 \end{gathered}
\end{equation}
A \emph{parity bank} means the four entries on one parity class.
When we choose one full optimizer at each even row, their four hidden
states form an \emph{optimizer bank}. A \emph{hidden column} records a
single hidden bit in those four states, in row order $000,011,101,110$.
Its weight is the number of ones. These columns, rather than the
numerical response entries, are what the later exchange arguments classify.

An odd-parity visible gauge exchanges the two banks, so we may arrange
$E_\Sigma\leq O_\Sigma$ when proving a gauge-invariant assertion. The four odd-neighbor
inequalities from Lemma~\ref{lem:majority} are
\begin{equation}\label{eq:neighbors}
 q\leq p+x+y,\quad r\leq p+x+z,\quad
 s\leq p+y+z,\quad t\leq x+y+z.
\end{equation}

\section{Nonnegative diagonal allocation}

The following elementary criterion is the algebraic engine of both local
proofs. Write $\Ep_{ij}$ for the cone of nonnegative tables on the visible
pair $ij$, lifted to the ternary cube.

\begin{lemma}[A compatible-hub allocation]\label{lem:allocation}
Suppose $F\geq0$ satisfies $E_\Sigma\leq O_\Sigma$, \eqref{eq:neighbors}, and the two
submodular $ab$ faces
\begin{equation}\label{eq:abfaces}
 p+z\leq r+s,\qquad q+t\leq x+y.
\end{equation}
Then
\begin{equation}\label{eq:B0}
 F\in\Ug_{000}+\Ep_{ac}+\Ep_{bc}
 \quad\Longleftrightarrow\quad
 s+t\leq E_\Sigma,\quad r+t\leq E_\Sigma,\quad r+s+t\leq E_\Sigma+z.
\end{equation}
Complementing $a,b$ gives the companion criterion
\begin{equation}\label{eq:B1}
 F\in\Ug_{001}+\Ep_{ac}+\Ep_{bc}
 \quad\Longleftrightarrow\quad
 s+q\leq E_\Sigma,\quad r+q\leq E_\Sigma,\quad r+s+q\leq E_\Sigma+p.
\end{equation}
In particular either right-hand side constructs a response in $\Wh_c$.
\end{lemma}
\begin{proof}
Set
\[
 \ell=r+t-z-x,\quad m=s+t-z-y,\quad
 L=\pos{\ell},\quad M=\pos{m}.
\]
The other $ac$ and $bc$ face differences are smaller by $O_\Sigma-E_\Sigma$.
Subtract an $ac$ table with diagonal cells $\alpha,L-\alpha$ and zero
off-diagonal cells, and a $bc$ table with diagonal cells
$\beta,M-\beta$. The residual has all six square differences nonpositive.
Writing $S$ for that residual, its entries are
\[
\begin{aligned}
 (S_{000},S_{001},S_{010},S_{011})
   &=(p-\alpha-\beta,\ q,\ r-\alpha,\ x-M+\beta),\\
 (S_{100},S_{101},S_{110},S_{111})
   &=(s-\beta,\ y-L+\alpha,\ z,\ t-L-M+\alpha+\beta).
\end{aligned}
\]
The corners $000,111$ bound the sum $\alpha+\beta$.
The four other changed entries bound $\alpha$ and $\beta$ separately;
$q,z$ remain nonnegative without a new condition.
Together with $0\leq\alpha\leq L$ and $0\leq\beta\leq M$, these entries
are nonnegative precisely when
\begin{align}\label{eq:allocation-intervals}
 \max(0,L-y)&\leq\alpha\leq\min(L,r),&
 \max(0,M-x)&\leq\beta\leq\min(M,s),\\[-2pt]
 L+M-t&\leq\alpha+\beta\leq p.\nonumber
\end{align}
For two intervals $[l_1,u_1],[l_2,u_2]$, their sums form
$[l_1+l_2,u_1+u_2]$. Expanding the maxima and minima in
\eqref{eq:allocation-intervals} therefore gives exactly
\begin{align}\label{eq:nine}
 L&\leq y+r,\ p+y,\ t+r; &M&\leq x+s,\ p+x,\ t+s;\\
 L+M&\leq p+y+x,\ t+r+s,\ p+t.\nonumber
\end{align}
This also supplies an explicit choice: start at both interval lower
endpoints, choose the sum
$\max(l_1+l_2,L+M-t)$, fill the first interval up to its upper endpoint,
and put the remaining increment in the second.

The six individual bounds in \eqref{eq:nine} each have one nonzero
positive-part case. Each of the three sum bounds has three: $\ell$
alone, $m$ alone, or both. The following fifteen identities therefore
cover every nonempty case; when both parts vanish the bound is automatic.
Put
\[
 \begin{gathered}
 N_t=x+y+z-t,\quad N_r=p+x+z-r,\quad N_s=p+y+z-s,\\
 Q=x+y-q-t,\quad G_r=E_\Sigma-r-t,\quad G_s=E_\Sigma-s-t,\quad
 G_*=E_\Sigma+z-r-s-t.
 \end{gathered}
\]
Under the hypotheses and the three right-hand inequalities in
\eqref{eq:B0}, these quantities are nonnegative. The following identities
verify every nonempty positive-part case in \eqref{eq:nine}; a zero case
has an already nonnegative left-hand upper bound.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Difference & Nonnegative expression\\\midrule
$y+r-\ell$ & $N_t$\\
$p+y-\ell$ & $G_r$\\
$t+r-\ell$ & $x+z$\\
$x+s-m$ & $N_t$\\
$p+x-m$ & $G_s$\\
$t+s-m$ & $y+z$\\
$p+x+y-\ell$ & $G_r+x$\\
$p+x+y-m$ & $G_s+y$\\
$p+x+y-\ell-m$ & $G_*+Q+q$\\
$t+r+s-\ell$ & $s+z+x$\\
$t+r+s-m$ & $r+z+y$\\
$t+r+s-\ell-m$ & $Q+q+2z$\\
$p+t-\ell$ & $N_r$\\
$p+t-m$ & $N_s$\\
$p+t-\ell-m$ & $G_*$\\\bottomrule
\end{tabular}
\end{center}
Thus \eqref{eq:allocation-intervals} is feasible, and its residual is a
nonnegative submodular table. Lemma~\ref{lem:star} gives the star.

For necessity, a nonnegative binary table $T$ with positive mixed
difference $d$ contains a nonnegative diagonal table of total $d$:
choose its first diagonal cell in
$[\max(0,d-T_{11}),\min(d,T_{00})]$. This interval is nonempty since
$d\leq T_{00}+T_{11}$. The remainder is nonnegative and submodular.
Starting from $F=S+T_{ac}+T_{bc}$, absorb these remainders into $S$.
The two remaining diagonal totals are at least $L,M$; decrease them to
$L,M$. Less subtraction retains nonnegativity, and the definitions of
$L,M$ retain submodularity. Hence \eqref{eq:nine} is necessary.
The bounds $L\leq p+y$ and $M\leq p+x$ imply $G_r,G_s\geq0$.
If $\ell,m>0$, the bound $L+M\leq p+t$ gives $G_*\geq0$.
If $\ell\leq0$, then $r+t\leq z+x$ and the neighbor bound for $s$
give $r+s+t\leq E_\Sigma+z$; the case $m\leq0$ is symmetric. This proves
\eqref{eq:B0}. Complementing both $a,b$ exchanges $p,z$ and $q,t$.
The resulting submodular gauge is $110$, which defines the same cone as
$001$ because full complementation preserves submodularity. This proves
\eqref{eq:B1}.
\end{proof}

\begin{lemma}[Transfer from a lower-parity upper response]\label{lem:transfer}
Let $F,G$ be nonnegative rational ternary tables. Suppose they agree at
the four even vertices, $F\leq G$ at the odd vertices, and $E_\Sigma\leq O_\Sigma(F)$.
If $G\in\Wh_h$, then
$F\in\Wh_h$ for the same hub $h$.
\end{lemma}
\begin{proof}
The neighbor inequalities for $F$ are automatic. For any odd vertex $o$,
Lemma~\ref{lem:majority} applied to $G$ gives
\[
 F(o)\leq G(o)\leq\sum_{e\sim o}G(e)=\sum_{e\sim o}F(e),
\]
because the even entries agree. Gauge the star part of $G$ to be submodular, using
Lemma~\ref{lem:star}. The gauges $g$ and $g\xor111$ define the same
submodular cone, so choose the representative with even parity.
It preserves both banks and all assumptions. Permute variables so $h=c$.
Now $G\in\Ug_{000}+\Ep_{ac}+\Ep_{bc}$. Its upper $ab$ face gives
$q_G+t_G\leq x+y$, which passes to $F$. Moreover
\[
 r+s-p-z=(O_\Sigma(F)-E_\Sigma)+(x+y-q-t)\geq0.
\]
Thus both $ab$ faces of $F$ are submodular. By the necessary direction
of Lemma~\ref{lem:allocation}, the three bounds on the right of
\eqref{eq:B0} hold for $G$, and odd decreases preserve them. The
sufficient direction now constructs $F$ with the same hub.
\end{proof}

Restricting hidden variables gives an upper response $G\geq F$.
If four chosen optimal extensions survive at the even boundaries, the
two responses agree there. Lemma~\ref{lem:transfer} is the precise
reason that such a restriction can prove membership without preserving
the odd costs pointwise. It is a qualified transfer statement, not
unrestricted coordinatewise downward closure. The lower-parity assumption
cannot be removed: $G=ab=(0,0,0,0,0,0,1,1)$ is a visible-pair response,
but lowering its odd entry at $111$ gives
$F=(0,0,0,0,0,0,1,0)$. This violates the majority inequality at $110$.

\begin{remark}\label{rem:boundary-only}
A sum of nonnegative visible pair tables, unaries and constants belongs
to every $\Wh_h$. For example, for $h=c$ gauge the omitted $ab$ table
submodular and realize it as a degenerate ternary star by
Lemma~\ref{lem:star}, keeping the $ac,bc$ tables visible. The same argument
applies after any permutation. No assertion that an arbitrary ternary
table is boundary-only is involved.
\end{remark}

\section{Five-edge fan fusion}

\begin{theorem}[Local fan fusion]\label{thm:fan}
For arbitrary nonnegative rational tables, the response
\begin{equation}\label{eq:fan}
 \min_{u,v}\{A(a,u)+B(b,v)+K(u,v)+C(c,u)+D(c,v)\}
\end{equation}
belongs to $\Wh_c$.
\end{theorem}

Gauge the path $a-u-v-b$ so that $A,K,B$ are submodular. This is possible
by choosing Boolean labels successively along a path. Flip $c$ if
necessary to arrange $E_\Sigma\leq O_\Sigma$; the three path signs do not change.
At fixed $c$ the two spokes are unary, so partial minimization gives the
two inequalities \eqref{eq:abfaces}. The neighbor inequalities hold by
Lemma~\ref{lem:majority}.

\subsection{A constant anti-aligned slice}

First suppose that at one value $c_1$ the fixed state $(u,v)=(0,1)$ is
optimal for every $a,b$. Let $c_0$ be the other value. Define
\[
 H(a,v)=\min_u\{A(a,u)+K(u,v)+C(c_0,u)\},\quad
 h(a)=\min_v H(a,v),\quad H'(a,v)=H(a,v)-h(a)\geq0.
\]
Submodularity of $K$ implies
\begin{equation}\label{eq:pathbound}
 H(a,1)-H(a,0)\leq K_{01}-K_{00},\qquad
 0\leq H'(a,1)\leq\max(0,K_{01}-K_{00})\leq K_{01}.
\end{equation}
Indeed take a minimizer for $H(a,0)$ and use
$K_{11}-K_{10}\leq K_{01}-K_{00}$.
With $M_F=\max F$, retain hidden variable $v$ and use the three arms
$H'(a,v),B(b,v),J(c,v)$, where
\[
 J(c_0,v)=D(c_0,v),\quad J(c_1,1)=D(c_1,1),\quad J(c_1,0)=M_F.
\]
Add the visible $ac$ table
\[
 T(a,c_0)=h(a),\qquad
 T(a,c_1)=A(a,0)+K_{01}+C(c_1,0)-H'(a,1)\geq0.
\]
At $c_0$ this is exact elimination of $u$. At $c_1$, choosing $v=1$
gives the fixed-state optimum; choosing $v=0$ costs at least $M_F$.
Thus this four-table replacement is exact. The state $(1,0)$ is handled
by complementing the whole path. All new cells are finite nonnegative
rationals.

\subsection{The four even witnesses}

For each boundary assignment choose the coordinatewise least optimizer
$(u,v)$. Such an optimizer exists because minimizers of a submodular
function are closed under meet. At fixed $c$ it is monotone in $(a,b)$.
To see this, apply submodular meet/join uncrossing to minimizers at
comparable boundary assignments; their meet and join are again
minimizers, and the least choices are ordered.

There is also a locality condition. When $a$ changes and the selected
$u$ stays fixed, selected $v$ cannot change: conditional on $u,b,c$ it
is the least minimizer of a one-variable energy independent of $a$.
The analogous assertion holds when $b$ changes with selected $v$ fixed.
Each hidden coordinate at fixed $c$ is one of
$0,1,a,b,a\wedge b,a\vee b$. The locality conditions leave exactly the
following possibilities; this list follows by substituting the six
functions in the two locality conditions.
\begin{center}
\begin{tabular}{@{}cl@{}}\toprule
Selected $u$ & Possible selected $v$\\\midrule
$0$ & $0,1,b$\\
$1$ & $0,1,b$\\
$a$ & $0,1,a,b,a\wedge b,a\vee b$\\
$b$ & $b$\\
$a\wedge b$ & $b,a\wedge b$\\
$a\vee b$ & $b,a\vee b$\\\bottomrule
\end{tabular}
\end{center}
For example, if $u=b$, locality in $a$ makes $v$ independent of $a$,
and locality in $b$ excludes constant $v$, leaving $v=b$.

Write
$h_0=h(000),h_3=h(011),h_5=h(101),h_6=h(110)$.
Monotonicity gives $h_0\leq h_6$ coordinatewise, and the preceding list
gives
\begin{equation}\label{eq:eleven}
\begin{split}
(h_3,h_5)\in\{&(00,00),(00,10),(00,11),(01,00),(01,01),\\
 &(01,10),(01,11),(10,10),(11,00),(11,10),(11,11)\}.
\end{split}
\end{equation}
One can also obtain this directly: if $u(01)>u(10)$, then $u=b$ and
locality forces $v=b$, giving $(11,00)$. If $v(01)<v(10)$, similarly
both equal $a$, giving $(00,11)$. Otherwise
$u(01)\leq u(10)$ and $v(01)\geq v(10)$ give the other nine possibilities.

Call a four-bit hidden column \emph{active} when it has one or three ones.
An inactive column has zero, two or four ones; on the even bank it is a
constant or one of the six visible literals. Restrict an inactive hidden
variable to that literal or constant. The resulting upper network
preserves the even witnesses. If $v=b$ or its complement, the remaining
network is a star with a visible $bc$ table. If $u=a$ or its complement,
it is a star with a visible $ac$ table. The other restrictions leave at
most a degree-two hidden vertex, which is minimized into a nonnegative
visible pair table. Thus the upper response belongs to $\Wh_c$, using
Remark~\ref{rem:boundary-only} when necessary. Transfer proves the result.

If both columns are active and identical, merge $u,v$; the upper response
is a star and transfer applies. If $h_0=h_6$ is $01$ or $10$,
monotonicity forces that state throughout $c=0$. If $h_3=h_5$ is $01$
or $10$, the fixed-$c$ list similarly forces that state throughout
$c=1$. These are the anti-aligned slice cases already constructed.

For all other active columns,
\[
 h_0\xor h_3\xor h_5\xor h_6=11.
\]
There are nine comparable choices of $(h_0,h_6)$. Combining this equation
with \eqref{eq:eleven}, after the cases just removed, gives the complete
remaining table:
\begin{center}\small
\begin{tabular}{@{}ccc@{}}\toprule
$h_0$ & $h_6$ & Remaining $(h_3,h_5)$\\\midrule
$00$&$00$&$(01,10)$\\
$00$&$01$&$(00,10),(01,11)$\\
$00$&$10$&$(01,00),(11,10)$\\
$00$&$11$&none\\
$01$&$01$&none\\
$01$&$11$&$(01,00),(11,10)$\\
$10$&$10$&none\\
$10$&$11$&$(00,10),(01,11)$\\
$11$&$11$&$(01,10)$\\\bottomrule
\end{tabular}
\end{center}
Endpoint interchange $(a,u)\leftrightarrow(b,v)$ and simultaneous
complementation of $a,b,u,v$ preserve the model, even bank and target hub.
The ten listed banks are their images of the three prototypes
\begin{equation}\label{eq:fanprototypes}
\begin{array}{c|cccc|ccc}
 &h_0&h_3&h_5&h_6&h_{100}^{*}&h_{010}^{*}&h_{111}^{*}\\\hline
 \mathrm A&00&01&10&00&00&00&11\\
 \mathrm B&00&00&10&01&00&01&10\\
 \mathrm C&00&01&11&01&00&01&11
\end{array}
\end{equation}
The last three columns specify legal odd test extensions, whose costs
$s^*,r^*,t^*$ bound the actual odd minima above.

\subsection{Nine cell identities}

Write table cells in the argument order of \eqref{eq:fan}, and put
$L_C=C_{00}+C_{10}$ and
$Z=K_{00}+K_{01}+K_{10}-K_{11}\geq2K_{00}\geq0$.
The point of the identities is to convert observable inequalities into
sums of nonnegative primitive cells. For example, in prototype A the
selected even states give
\[
\begin{aligned}
 E_\Sigma={}&2A_{00}+A_{10}+A_{11}
             +2B_{00}+B_{10}+B_{11}\\
           &+2K_{00}+K_{01}+K_{10}
             +2C_{00}+C_{10}+C_{11}
             +2D_{00}+D_{10}+D_{11},\\
 s^*+t^*={}&A_{10}+A_{11}+B_{00}+B_{11}
             +K_{00}+K_{11}+C_{00}+C_{11}+D_{00}+D_{11}.
\end{aligned}
\]
Subtracting yields the first row below; its only signed-looking term is
$Z$, which is nonnegative by submodularity of $K$.
The test states need not be optimal: $s\leq s^*$ and $t\leq t^*$ imply
$E_\Sigma-s-t\geq E_\Sigma-s^*-t^*$.
The other eight rows use the same cell cancellation with the specified
test states. All nine identities are retained below.
\begin{center}\small
\begin{tabular}{@{}cll@{}}\toprule
 & Expression & Exact right-hand side\\\midrule
A&$E_\Sigma-s^*-t^*$&$2A_{00}+B_{00}+B_{10}+Z+L_C+D_{00}+D_{10}$\\
A&$E_\Sigma-r^*-t^*$&$A_{00}+A_{10}+2B_{00}+Z+L_C+D_{00}+D_{10}$\\
A&$E_\Sigma+z-r^*-s^*-t^*$&$A_{00}+A_{10}+B_{00}+B_{10}+Z+L_C+D_{00}+D_{10}$\\
B&$E_\Sigma-s^*-t^*$&$2A_{00}+B_{00}+B_{11}+K_{00}+K_{01}+L_C+D_{10}+D_{01}$\\
B&$E_\Sigma-r^*-t^*$&$A_{00}+A_{10}+2B_{00}+2K_{00}+L_C+D_{00}+D_{10}$\\
B&$E_\Sigma+z-r^*-s^*-t^*$&$A_{00}+A_{10}+B_{00}+B_{11}+K_{00}+K_{01}+L_C+D_{10}+D_{01}$\\
C&$E_\Sigma-s^*-t^*$&$2A_{00}+B_{01}+B_{11}+2K_{01}+L_C+D_{11}+D_{01}$\\
C&$E_\Sigma-r^*-t^*$&$A_{00}+A_{10}+B_{00}+B_{01}+K_{00}+K_{01}+L_C+D_{00}+D_{11}$\\
C&$E_\Sigma+z-r^*-s^*-t^*$&$A_{00}+A_{10}+B_{01}+B_{11}+2K_{01}+L_C+D_{11}+D_{01}$\\\bottomrule
\end{tabular}
\end{center}
Replacing tests by actual minima preserves each nonnegative inequality.
Hence the three bounds in \eqref{eq:B0} hold in every prototype.
Lemma~\ref{lem:allocation} supplies the desired presentation; undoing
the two symmetries and gauges proves Theorem~\ref{thm:fan}.

\section{A six-edge compression with a compatible pair}

\begin{theorem}[Compatible local compression]\label{thm:g5}
The response
\begin{equation}\label{eq:g5}
 \min_{u,v}\{A(a,u)+P(a,v)+B(b,u)+Q(b,v)+C(c,u)+K(u,v)\}
\end{equation}
belongs to $\Wh_a\cup\Wh_c$. Exchanging $a,b$ gives the separate
companion conclusion $\Wh_b\cup\Wh_c$. In particular the first
conclusion is compatible with the prescribed pair $ac$.
\end{theorem}
\begin{proof}
The primitive cells remain nonnegative; no assumption is made on the signs of their mixed differences. Flip a visible coordinate if necessary
so $E_\Sigma\leq O_\Sigma$ and select any optimal hidden pair at each even vertex.
An inactive hidden column is a visible literal or a constant on that bank.
Restrict it accordingly and use Lemma~\ref{lem:transfer}.
For $v=a,1-a,b,1-b$ the upper network is a star on $u$ with only a
visible $ab$ table, hence is in $\Wh_a$. For $v=c,1-c$ it is a star
with $ac,bc$, hence is in $\Wh_c$; constant $v$ leaves a star.
For $u=a,1-a,b,1-b$ or constant $u$, the remaining $v$ has at most two
boundary neighbors, giving a boundary-only response. For $u=c,1-c$,
it is a star with $ac,bc$. All these cases have the required hub.

If the two active columns have the same minority location, complement one
hidden label if necessary and identify $u=v$. This gives an upper star,
so transfer again applies. Suppose their minority locations differ.
Complement $u$ so its column has one zero. XOR the boundary by its
minority vertex, an even-parity translation. Complement $v$ so its column
has one one. Thus the normalized $u$ column is $0111$ in even row order,
and the $v$ spike is at $011,101$ or $110$. The graph and the two allowed
hub labels are unchanged. The two principal banks are
\[
\begin{array}{c|cccc}
 &h_{000}&h_{011}&h_{101}&h_{110}\\\hline
 \mathrm I&00&11&10&10\\
 \mathrm {II}&00&10&10&11.
\end{array}
\]
The third spike is treated below with its hub compatibility retained.

There is no $cv$ factor in \eqref{eq:g5}. At the three nonzero even
vertices $u=1$. Swapping just the $c$ coordinates between the selected
extensions at $101,110$ preserves every factor cell as a multiset and
gives boundaries $100,111$. Similarly use $011,110$. Therefore
\begin{equation}\label{eq:recombinations}
 s+t\leq y+z,\qquad r+t\leq x+z.
\end{equation}
For the first comparison, the two even rows are $101$ and $110$.
The selected $u$ equals $1$ at both. Swapping $c$ therefore exchanges
the two evaluations of $C(c,u)$, while the cells of $A,P,B,Q,K$
stay with their original configurations. There is no $cv$ table to
couple the moved bit to $v$. The resulting odd test energies sum to
$y+z$, and their actual minima are no greater, giving $s+t\leq y+z$.

Together with $E_\Sigma\leq O_\Sigma$, these also give
$p+x\leq q+r$ and $p+y\leq q+s$. Thus both $bc$ faces and both
$ac$ faces of the actual response are submodular.

For prototype I apply the allocation lemma with hub $a$. The required
conditions, after permuting variables, are
\begin{equation}\label{eq:hub-a}
 s+t\leq y+z,\quad r+t\leq E_\Sigma,\quad q+t\leq E_\Sigma,
 \quad q+r+t\leq E_\Sigma+x.
\end{equation}
The first is \eqref{eq:recombinations}. For the second, the tests
$h_{010}=11,h_{111}=10$ have total cost exactly $x+z\leq E_\Sigma$.
For the last two use
$h_{001}=10,h_{010}=11,h_{111}=10$. Direct cell expansion gives
\begin{align*}
 E_\Sigma-q^*-t^*={}&A_{00}+A_{11}+P_{01}+P_{10}+B_{00}+B_{11}
             +Q_{00}+Q_{11}\\[-2pt]
             &+C_{00}+C_{01}+K_{00}+K_{11},\\
 E_\Sigma+x-q^*-r^*-t^*={}&A_{00}+A_{11}+P_{01}+P_{10}+B_{00}+B_{11}
             +Q_{00}+Q_{11}\\[-2pt]
             &+C_{00}+C_{11}+K_{00}+K_{11}.
\end{align*}
All coefficients are nonnegative. Thus
$F\in\Ug_{000}+\Ep_{ab}+\Ep_{ac}\subseteq\Wh_a$.

The spike at $101$ is obtained from I by exchanging $a,b$, so initially
it gives $F=S+T_{ab}+T_{bc}$ with $S\geq0$ submodular. It is not
enough merely to interchange the names of the allowed hubs. By
\eqref{eq:recombinations}, the observed $bc$ faces are submodular.
They are the $bc$ faces of $S+T_{bc}$, since $T_{ab}$ makes no
contribution to them. The other pair-face families of $S+T_{bc}$ are
unchanged from $S$. Hence $S+T_{bc}$ is nonnegative submodular and can
be made a star. Retaining only $T_{ab}$ proves membership in $\Wh_a$.

For prototype II, tests $h_{001}=h_{111}=10$ have total cost $x+y$.
Thus $q+t\leq x+y$, and parity gives $p+z\leq r+s$.
For the three remaining bounds in \eqref{eq:B0} use instead
$h_{100}=10,h_{010}=10,h_{111}=11$. These are separate legal tests;
they need not agree with the preceding test at $111$. Expansion gives
\begin{align*}
 E_\Sigma-s^*-t^*={}&A_{00}+A_{01}+2P_{00}+B_{00}+B_{11}+Q_{00}+Q_{10}\\[-2pt]
             &+C_{00}+C_{11}+K_{00}+K_{10},\\
 E_\Sigma-r^*-t^*={}&A_{00}+A_{11}+P_{00}+P_{10}+B_{00}+B_{01}+2Q_{00}\\[-2pt]
             &+C_{00}+C_{11}+K_{00}+K_{10},\\
 E_\Sigma+z-r^*-s^*-t^*={}&A_{00}+A_{11}+P_{00}+P_{11}+B_{00}+B_{11}
                    +Q_{00}+Q_{11}\\[-2pt]
             &+C_{00}+C_{11}+K_{00}+K_{11}.
\end{align*}
They are nonnegative, so allocation gives $\Wh_c$. All column pairs
have now been covered. Undoing the gauges preserves the stated hubs.
\end{proof}

\section{Graph reductions and prescribed interfaces}

We include the graph arguments to make explicit the passage from the
local statements to arbitrary finite input size. A width-two tree
decomposition has bags of size at most three and the running-intersection
property. A \emph{2-tree} is obtained from a triangle by repeatedly
adding a vertex adjacent to both ends of an existing edge.

\begin{lemma}[Low-degree elimination and completion]\label{lem:completion}
A hidden vertex of actual graph degree at most two can be eliminated
exactly, retaining nonnegative rational factors and width at most two.
Every graph of width at most two on at least three vertices is contained
in a 2-tree on the same vertex set.
\end{lemma}
\begin{proof}
Include the hidden unary term when minimizing at that vertex. Degree
zero gives a constant, degree one a unary table, and degree two a binary
table on its neighbors, all nonnegative and rational. For degree two,
filling the neighbor pair and deleting the vertex is an incident-edge
contraction, followed by removal of loops and duplicates. Its graph is
therefore a minor. Degree zero and one use deletion. Any protected
visible edge is retained because only hidden vertices are eliminated.

For the completion assertion, prune bags contained in their neighbors.
If more than three vertices remain, a leaf-private vertex has at most
two neighbors, all in its bag. Remove it and fill its neighbor pair if
necessary; the same minor argument retains width two. Repeat down to
three vertices and fill their triangle. Reinsert vertices in reverse
order on the filled edge joining their two neighbors. For one neighbor,
choose any current edge incident with it; for none, any current edge.
This constructs a same-vertex 2-tree containing every original edge.
Boundary vertices may be removed temporarily in this graph construction;
their costs are not minimized.
\end{proof}

\begin{lemma}[Ears of a 2-tree]\label{lem:ears}
A 2-tree has a tree of triangle bags with edge separators and running
intersection. A leaf bag has a private degree-two vertex, called an ear.
For a 2-tree with at least four vertices, degree-two vertices are pairwise
nonadjacent. In particular a nontrivial triangle-bag tree has at least two
distinct nonadjacent ears.
\end{lemma}
\begin{proof}
Attach each newly created triangle to an earlier triangle containing its
attachment edge. This gives the asserted bag tree, and the leaf assertion
follows immediately. If degree-two vertices $x,y$ were adjacent, their
unique common triangle would have a third vertex $z$. All three edges
of that triangle touch $x$ or $y$. A neighboring triangle bag would
therefore give one of them an extra neighbor. The triangle-bag tree
could have no other bag, contradicting the vertex count.
\end{proof}

After eliminating every hidden vertex of actual degree at most two,
each hidden vertex has degree at least three in any completion. Thus
every ear of that completion is a boundary vertex.

\subsection{A prescribed pair}

\begin{proof}[Proof of Theorem~\ref{thm:main}(1)]
Induct on the hidden count. Perform all low-degree hidden eliminations.
If no hidden vertex remains, the response is a sum of visible pair tables,
unaries and a constant, so Remark~\ref{rem:boundary-only} applies. Otherwise complete
$G+ab$ to a same-vertex 2-tree. It has at least two boundary ears.
The adjacent vertices $a,b$ cannot both be ears. Thus $c$ and one of
$a,b$ are ears; interchange $a,b$ so the latter is $a$.
Its two completion neighbors are $b$ and a hidden vertex $u$: the other
neighbor cannot be the nonadjacent ear $c$. Its actual factors are
therefore confined to $ab,au$ and a unary term. Pack that unary into
$au$, allowing a zero table for an absent completion edge.

Remove $a$ and promote $u$ to a boundary. The residual graph together
with protected edge $ub$ lies in the 2-tree with $a$ removed and has
one fewer hidden vertex. Induction gives a residual presentation in
$\Wh_b$ or $\Wh_u$ on boundaries $u,b,c$. Write its star center as $z$.

For $\Wh_b$, the residual visible tables are $ub,bc$.
Attach $au$ and hide $u$. Apart from external $ab,bc$ tables, the
five-edge core has rim $a-u-z-c$ and hub $b$:
\[
 au,\ uz,\ zc,\ bu,\ bz.
\]
Theorem~\ref{thm:fan} returns $\Wh_b$; aggregate the external tables.
For $\Wh_u$, the six core scopes are
\[
 au,\ uz,\ bz,\ cz,\ ub,\ uc.
\]
In Theorem~\ref{thm:g5} substitute
\[
 (a,b,c,u,v)_{\rm local}=(b,c,a,u,z)_{\rm current}.
\]
Its conclusion is current $\Wh_b\cup\Wh_a$. Both hubs allow the
external $ab$ table. This is why a compatible-hub local conclusion,
rather than an arbitrary one-hidden-bit conclusion, was needed.

Every recursive step decreases hidden count, proving the induction.
Conversely $\Wh_a$ has bags $\{a,b,z\},\{a,c,z\}$ and $\Wh_b$ has
bags $\{a,b,z\},\{b,c,z\}$. Each has width two and contains $ab$ in
a bag, whether its visible table is nonzero or not.
\end{proof}

\subsection{A prescribed hub}

\begin{proof}[Proof of Theorem~\ref{thm:main}(2)]
After low-degree elimination, the no-hidden case is boundary-only.
Otherwise complete $G+ac+bc$ to a 2-tree. Its ears must be $a,b$:
there are at least two, none is hidden, and $c$ is adjacent to both
other boundary vertices. The triangle-bag tree has exactly two leaves,
so it is a path. Its endpoint bags contain $a,c$ and $b,c$ respectively.
Running intersection puts $c$ in every bag.

Deleting $c$ leaves a connected tree. One can see this directly by
deleting $c$ from each triangle bag; alternatively, the edge count of a
2-tree leaves $n-2$ edges on $n-1$ vertices. Each hidden vertex has
completion degree at least three and hence degree at least two after
$c$ is deleted. The only leaves are $a,b$, so this tree is a path.
The completion is consequently a fan about $c$. Each hidden internal
rim vertex has completion degree exactly three and actual degree at
least three, so both rim edges and its spoke are actual. The two
visible endpoint spokes may be zero completion edges.

If there are at least two hidden rim vertices, apply
Theorem~\ref{thm:fan} to the first two, with the next rim vertex
temporarily treated as the local third boundary and $c$ as hub.
This replaces two hidden vertices by one, retaining only a spoke at
the starting endpoint and a spoke at the next rim vertex. Aggregate
the latter into the remaining fan. Repeat. The zero-hidden case is
boundary-only; the one-hidden case is already a star with visible
$ac,bc$. This proves $F\in\Wh_c$.
The converse bags $\{a,c,z\},\{b,c,z\}$ are immediate.
\end{proof}

\section{A finite interface kernel}\label{foundation:kernel-section}

\begin{proof}[Proof of Theorem~\ref{thm:main}(3)]
Eliminate all hidden vertices of actual degree at most two and choose
a same-vertex 2-tree completion $T$. If $T$ contains a visible-visible
edge, part (1) applies even if that edge was inserted with a zero table.
It gives one hidden bit and five tables. Suppose no such edge exists.

Every leaf triangle bag has a distinct private boundary ear. Hence a
triangle-bag tree has at most three leaves. If it has three, it has
exactly one degree-three bag and no higher-degree bag. Choose that bag
as center. Each of the three boundaries is private at its own leaf end,
so the central triangle is all hidden. Three bag-path arms attach through
edge separators, with exactly one boundary on each arm. Distinct arms
may use the same central edge; no distinct-attachment hypothesis is made.

If the bag tree has two leaves, it is a path. Choose a central bag in
the connected bag interval of the third boundary, the one not serving
as a private endpoint ear. The center consists of that boundary and
two hidden vertices, since there is no visible pair. Its two arms
lead to the other two boundaries. If the central boundary occurs
farther along an arm, running intersection makes it one of that arm's
separator arguments; it is not an additional terminal.

Allocate every actual factor to the center or to a unique arm. A factor
contained in several bags can be assigned to any one of them; running
intersection ensures consistency on separators. Each arm has three
interface vertices: the two vertices of its central edge separator
and its external boundary. The separator pair is protected in a bag.
By part (1), its eight-entry response has a star and at most two
visible pairs, with a hub at one separator endpoint. One pair is the
separator pair itself, and is absorbed into the central triangle
table on that edge. The other joins the arm boundary to its separator
hub. If several arms have the same separator, their separator tables are
all added to that same central edge table. Equality holds for every
separator assignment, so gluing these
replacements preserves every external boundary minimum.

With an all-hidden center there are three central hidden vertices and
one star center on each of three arms, giving six hidden bits. There
are three central pair tables and at most four remaining tables per
arm, giving $3+3\cdot4=15$. With a boundary-centered triangle there
are two central hidden vertices and two arm centers, giving four
hidden bits and at most $3+2\cdot4=11$ tables. Nonnegative unary and
constant terms pack into incident central or arm tables.

For completeness, width two of the replacement is explicit. Keep the
central triangle bag. For an arm with separator $i,j$, star center
$z$ and boundary $d$, attach bag $\{i,j,z\}$, then attach
$\{h,d,z\}$, where $h\in\{i,j\}$ is the chosen hub. These bags
cover every retained arm scope and satisfy running intersection.
\end{proof}

\section{Observable-grid synthesis}

\begin{corollary}[A bounded observable-grid presentation]\label{cor:grid}
Suppose a response in $\Wh_h$ has entries in $D^{-1}\mathbb Z$ for
a positive integer $D$. It has a presentation with at most five
nonnegative binary tables whose cells are all in
$D^{-1}\mathbb Z\cap[0,\max F]$. This applies in particular to the
compatible local and prescribed-interface replacements above, even
if their original factors use a finer grid.
\end{corollary}
\begin{proof}
Gauge the star submodular, choosing an even representative, and orient
the lower bank to be even if necessary. More explicitly, first choose
the lower bank by a visible XOR. Then gauge the star part submodular
using the even representative; this preserves that bank.
The neighbor inequalities hold by Lemma~\ref{lem:majority}, and
Lemma~\ref{lem:allocation} reconstructs the presentation from observable
entries. The interval endpoints, chosen feasible sum and distribution
of slack use only maxima, minima, addition and subtraction. All
diagonal cells and the nonnegative submodular residual are therefore
on the same grid. The affine-plane construction in
Lemma~\ref{lem:star} also uses only these operations. Put each branch
constant into one arm rather than dividing it among the three.

Let $M=\max F$ and clamp every constructed primitive cell at $M$.
At each boundary an original optimizer of total cost at most $M$ uses
no larger cell, since all cells are nonnegative, so its cost survives.
Any changed assignment has a clamped cell equal to $M$ and all other
cells nonnegative, hence still costs at least $M\geq F$ at that
boundary. Unchanged assignments retain their costs. Thus all eight
minima and the grid are preserved.
\end{proof}


\section{Sharpness of the compatible five-table bound}

In this section a binary table is counted by its unordered pair scope,
after aggregating repeated or reversed factors. Unary and constant terms
are free in this count. This convention gives a stronger lower bound than
counting separate occurrences on the same pair.

For distinct $i,j,k\in\{a,b,c\}$, write
\[
\begin{aligned}
 \Delta_{ij}^{s}F
 &=F(i=0,j=0,k=s)+F(i=1,j=1,k=s)\\
 &\quad-F(i=0,j=1,k=s)-F(i=1,j=0,k=s),\qquad s\in\B,
\end{aligned}
\]
and set
\[
 C(F)=F_{111}-F_{110}-F_{101}-F_{011}
       +F_{100}+F_{010}+F_{001}-F_{000}.
\]
A conditional pair-face family \emph{strictly reverses} when its two
differences have opposite strict signs. The cancellation identity
$\Delta_{ij}^{1}F-\Delta_{ij}^{0}F=C(F)$ shows that one strictly reversing
family already forces $C(F)\ne0$.

\begin{theorem}[A universal four-scope obstruction]\label{thm:five-sharpness}
If a ternary Boolean response has strictly reversing conditional faces
in at least two pair families, it has no realization with at most four
binary pair scopes. This holds for every finite number of Boolean hidden
variables, with arbitrary finite signed real pair tables, unary terms
and constants; no width or interface restriction is imposed on the
competing realization.
\end{theorem}
\begin{proof}
First suppose there is at most one hidden bit $z$. With no hidden bit,
the response is a sum of terms of arity at most two and has $C(F)=0$.
The same is true if $z$ has at most two neighbors: eliminating it adds a
term on at most those two neighbors. Otherwise its three incident scopes
are a star on $a,b,c$, and at most one additional visible pair remains.
Independently flip each visible bit, if necessary, to make its incident
star table submodular. Signed unary and constant terms do not change
submodularity. Partial minimization of the joint submodular star is
submodular by the meet-and-join argument in Lemma~\ref{lem:star}.
Undoing the flips exchanges the two faces of a pair and/or multiplies
both differences by the same sign. Thus no pair family of the star
response strictly reverses. A visible pair term changes only its own
family, so one such term cannot produce two strictly reversing families.

For an arbitrary hidden count, decompose the pair-scope graph into
connected components. If none meets all three boundaries, every
component response depends on at most two boundaries, giving $C(F)=0$.
Consequently one component contains all three boundaries, and every
other component contributes only a constant. If that component has $H$
hidden vertices, connectedness requires at least $H+2$ pair scopes.
The four-scope hypothesis gives $H\leq2$. The cases $H=0,1$ were just
settled. For $H=2$, the five-vertex component has exactly four edges and
is a tree. Both hidden degrees cannot be at least three, since the three
positive boundary degrees would then give total degree at least nine,
whereas the tree has total degree eight. Eliminate a hidden vertex of
degree one or two, including its unary term. This deletes one edge, or
replaces two edges by at most one, leaving at most one hidden bit and
at most three scopes. The preceding argument applies again. All costs
and variable sets are finite, so these eliminations are well-defined
even for signed costs.
\end{proof}

\begin{corollary}[Sharpness without optimizer ties]\label{cor:five-witness}
The compatible one-hidden-bit, five-table upper bound is sharp, even
against arbitrary-hidden signed realizations. It is attained by a
width-two network with a unique hidden optimizer at every boundary,
and also by such a network with strictly positive integer primitive
cells.
\end{corollary}
\begin{proof}
Consider
\[
 F^{\dagger}(a,b,c)=\min\{4(a+b+c),5\}+2ac+2bc
        =(0,4,4,7,4,7,5,9),
\]
where the vector uses lexicographic order $4a+2b+c$. A five-table
presentation, with cells listed as $00,01,10,11$ in the displayed
argument order, is
\[
\begin{array}{c@{\qquad}c}
 T_{az}(a,z)=(0,5,4,5), & T_{bz}(b,z)=(0,0,4,0),\\
 T_{cz}(c,z)=(0,0,4,0), & T_{ac}(a,c)=(0,0,0,2),\\
 T_{bc}(b,c)=(0,0,0,2). &
\end{array}
\]
The two hidden branches are $4(a+b+c)+2ac+2bc$ and
$5+2ac+2bc$. Their absolute gaps are
$(5,1,1,3,1,3,3,7)$, so the optimizer is unique at all eight boundaries.
The conditional differences are
\[
 (\Delta_{ab}^{0}F^{\dagger},\Delta_{ab}^{1}F^{\dagger})=(-3,-1),\qquad
 (\Delta_{ac}^{0}F^{\dagger},\Delta_{ac}^{1}F^{\dagger})
 =(\Delta_{bc}^{0}F^{\dagger},\Delta_{bc}^{1}F^{\dagger})=(-1,1),
 \qquad C(F^{\dagger})=2.
\]
Theorem~\ref{thm:five-sharpness} excludes four scopes. Since $C(F^{\dagger})\ne0$,
no hidden-free presentation exists either. The displayed presentation
therefore attains the exact five-scope and one-hidden minima
simultaneously. The bags $\{a,c,z\}$ and $\{b,c,z\}$ certify width two
and prescribed hub $c$; they also retain either protected pair $ac$ or
$bc$.

Adding one to every cell of each of the five tables makes all twenty
primitive cells strictly positive integers. Each full assignment gains
exactly five, so the resulting response is
\[
 F^{\dagger}+5=(5,9,9,12,9,12,10,14).
\]
Its branch gaps and face differences are unchanged, and the same exact
resource minima follow. Positivity here applies to the shifted response,
not to a positive-cell presentation of the unshifted $F^{\dagger}$.
\end{proof}

The five-edge, one-auxiliary $K_4$-minus-edge topology is already familiar
in cubic quadratization~\cite[Example~3 and Definition~8]{anthony-et-al};
it is explicitly catalogued in~\cite[Figure~2(c), Table~I]{dattani-chancellor}.
The scope obstruction above concerns competing presentations with any
finite hidden count, rather than novelty of that gadget graph or the
domination-based notion of a prime one-auxiliary quadratization.

The obstruction also holds throughout a tie-free rational parameter
family. For
\[
 1<\tau<\tfrac32,\qquad
 \tau-1<\alpha<2-\tau,\qquad \tau-1<\beta<2-\tau,
\]
put
\[
 F_{\tau,\alpha,\beta}
 =\min\{a+b+c,\tau\}+\alpha ac+\beta bc.
\]
The same five-scope construction gives two untied branches, and
\[
\begin{aligned}
 \Delta_{ab}F&=(\tau-2,1-\tau),\\
 \Delta_{ac}F&=(\tau-2+\alpha,1-\tau+\alpha),\\
 \Delta_{bc}F&=(\tau-2+\beta,1-\tau+\beta),\\
 C(F)&=3-2\tau>0.
\end{aligned}
\]
The last two families strictly reverse. Each member consequently has
exact five-scope and one-hidden minima. This family is open in its
displayed parameter domain; no claim of openness in the full
eight-dimensional response space is needed. These sharpness statements
do not assert that six hidden bits or fifteen scopes are necessary for
the general kernel.

\section{Primitive-grid compression and bounded output cells}

The observable grid of a compatible one-star response and the primitive
grid of a general input network are different data. The following result
uses the original primitive grid throughout the graph construction. The
observable-grid corollary above remains a separate assertion for
$\Wh_h$.

\begin{corollary}[Primitive-input grid]\label{cor:primitive-grid}
Suppose every original primitive cell in \eqref{eq:response} lies in
$D^{-1}\mathbb Z$, where $D$ is a positive integer. Put
\[
 M=\max_{x\in\B^3}F(x),\qquad
 Q=\sum_{A\text{ an original primitive occurrence}}\max A.
\]
Every replacement in Theorem~\ref{thm:main} may be chosen with all its
primitive binary cells in $D^{-1}\mathbb Z\cap[0,M]$, retaining the
corresponding resource bounds. In particular, the general replacement
has at most sixty binary cells, each encodable as $r/D$ with
\[
 0\leq r\leq DM\leq DQ.
\]
Thus, writing $N=DQ\in\mathbb Z_{\geq0}$, the cell encoding uses
$O(\log(N+1)+\log(D+1))$ bits per cell. The all-zero case is included.
\end{corollary}
\begin{proof}
A conditional response of a finite fragment whose cells lie on the
supplied grid is a finite minimum of finite sums on that grid. Exact
low-degree hidden elimination, factor aggregation, nonnegative packing
of unary and constant terms, and zero completion tables all preserve it.

For each local compatible-hub synthesis, choose the feasible allocation
in \eqref{eq:allocation-intervals} by starting at the two lower endpoints,
raising their sum into its allowed interval, and distributing the slack
within the two capacities. These choices use only addition,
subtraction, minimum and maximum. The residual and the two affine
majorants in Lemma~\ref{lem:star} therefore remain on the same grid.
Put each branch's nonnegative constant wholly in one arm, without
division. Applying these choices in the prescribed-interface inductions
and the central-triangle gluing preserves the primitive grid at every
step and gives the same table and hidden-bit bounds.

On the completed full replacement, pack any remaining unary and
constant terms into its binary templates and clamp every primitive cell
to $M$. At a fixed boundary $x$, an old minimizing assignment has cost
$F(x)\leq M$. Since every term is nonnegative, none of its cells exceeds
$M$, so that assignment is unchanged. Any altered assignment contains
a newly clamped cell equal to $M$ and has total cost at least
$M\geq F(x)$. Unchanged assignments retain their costs. Hence every
boundary minimum is preserved, including when $M=0$. The clamp also
preserves the grid and graph. Finally $M$ is a grid value and every
original full-assignment energy is at most $Q$, giving $DM\leq DQ$.
\end{proof}

This is not a coarsest-observable-grid theorem for the general kernel:
the eight values of $F$ may lie on a coarser grid than its original
primitive cells. The final clamp above is a statement about the completed
nonnegative replacement. It does not promise equivalence of a clamped
fragment under arbitrary later attachments to its internal variables.
The output encoding bound alone is not a runtime or intermediate-bit
bound; those are supplied by the separate algorithmic construction.

\section{Constructive interface replacement}
\label{sec:algorithm}
The protected-interface and finite-kernel proofs are constructive: every
replacement is specified by finite nonnegative table operations, and
Corollary~\ref{cor:primitive-grid} preserves the supplied primitive grid.
We do not need a separate ear-based operation-count claim for the results
below. The executable sharp construction instead computes all eight
response values from a supplied decomposition and applies the fixed-size
table constructor, as proved in Section~\ref{alg:section}. Its message
invariant, input validation and conservative bit bound are stated there.

\section{Sharp compression of the full response}\label{dc:section}

The interface theorem proved above gives a finite kernel, but its auxiliary
vertices need not be retained.  We now replace the kernel by at most three
hidden bits and nine pair scopes.  The proof separates a restriction, which
preserves only four response values, from a subsequent allocation, which
restores the other four values exactly.

\begin{theorem}[Sharp ternary compression]\label{dc:main}
Let $F$ be the absolute response of a finite Boolean network with three
ordered distinct boundary vertices, finite nonnegative rational costs of
arity at most two, and ordinary interaction-graph treewidth at most two.
Then $F$ has a nonnegative rational realization of ordinary treewidth at
most two with at most three hidden bits and nine genuine pair scopes.
If $F(\{0,1\}^3)\subseteq\delta\mathbb Z$ for a rational $\delta>0$,
all output cells can be chosen in $[0,\max F]\cap\delta\mathbb Z$,
regardless of the source's finer grid.  For $F=0$ all output cells are zero.
Both resource bounds are sharp, even when lower-bound competitors may use
finite signed real costs; the nine-scope lower bound allows arbitrarily
many hidden bits.
\end{theorem}

We use $E=\{000,011,101,110\}$ and $O=\{001,010,100,111\}$.
A response has \emph{strict even faces} if for every two distinct
$e,e'\in E$, the other vertices $o,o'$ of their square face satisfy
\begin{equation}\label{dc:strict}
 F(e)+F(e')<F(o)+F(o').
\end{equation}
This is a condition on sums, and does not require every even value to be
smaller than every odd value.  Replacing $<$ by $\leq$ defines weak even
faces.  Complementing one boundary bit exchanges the two parity banks.

\begin{lemma}[Two elementary response tests]\label{dc:majority}
Every nonnegative pairwise Boolean response satisfies
\begin{equation}\label{dc:neighbor}
 F(\xi)\leq\sum_{d_H(\xi,\eta)=1}F(\eta)
 \qquad(\xi\in\{0,1\}^3).
\end{equation}
Moreover, either some boundary pair has conditional mixed differences of
the same weak sign, or a boundary complementation gives strict even faces.
\end{lemma}
\begin{proof}
Choose optimal full assignments at the three neighbors of $\xi$ and take
their coordinatewise majority. Its boundary is $\xi$.  On every factor of
arity at most two its cell coincides with the cell of at least one of the
three assignments: for each of the at most two coordinates the majority
bit occurs in at least two assignments, and the two sets intersect.
Nonnegativity bounds that cell by the sum of the three original cells.
Summing factors and then minimizing proves \eqref{dc:neighbor}, including
the absolute constant.

For example write
$D_{ab}(c)=F(0,0,c)+F(1,1,c)-F(0,1,c)-F(1,0,c)$.
If no pair has the same weak sign in its two slices, all these pairs
have strict opposite signs.  The three differences
$D_{ab}(1)-D_{ab}(0)$, $D_{ac}(1)-D_{ac}(0)$ and
$D_{bc}(1)-D_{bc}(0)$ equal the same third mixed difference.
If it is positive, all three zero-slice differences are negative and
all three one-slice differences positive, precisely \eqref{dc:strict}.
If it is negative, complement one boundary bit.
\end{proof}
\subsection{The branch with a nonswitching pair}\label{dc:nonswitch-section}

\begin{lemma}[Six-cycle decomposition]\label{dc:nonswitch}
A nonnegative rational table satisfying \eqref{dc:neighbor} and having a
pair with the same weak conditional sign is a sum of two nonnegative
three-arm-star responses.  It therefore needs at most two independent
hidden bits and six pair scopes, with cells in
$[0,\max F]\cap\delta\mathbb Z$ whenever $F$ lies on that grid.
No treewidth hypothesis on a source is needed for this assertion.
\end{lemma}
\begin{proof}
Permute and complement coordinates so that both $ab$ mixed differences
are nonpositive.  Put
\begin{gather*}
 P=F_{000},\quad Q=F_{110},\quad U=F_{001},\quad V=F_{111},\\
 r=F_{010},\quad s=F_{100},\quad r'=F_{011},\quad s'=F_{101},
 \qquad A=P+Q,\quad B=U+V.
\end{gather*}
The hypotheses are exactly nonnegativity of the cyclic six-vector
\begin{equation}\label{dc:c6}
 (A,r,r',B,s',s)
\end{equation}
and the condition that each coordinate is at most the sum of its two
cycle neighbors.  Indeed the inequalities at $A,B$ are the two $ab$
submodular inequalities, and the other four are
$r\leq A+r'$, $r'\leq r+B$, $s'\leq B+s$, $s\leq s'+A$.
The remaining majority inequalities follow, for example
$P\leq A\leq r+s\leq r+s+U$.

We give a structural description of this six-cycle cone rather than
importing a list of rays.  For a finite graph, consider
$z\geq0$ with $z_i\leq\sum_{j\sim i}z_j$.
The positive support of an extreme ray is connected, since otherwise its
support components split it into feasible nonzero vectors.  If adjacent
positive vertices are both tight, their inequalities imply equality of
their values and absence of every other positive neighbor; the support is
one edge.  Otherwise the tight positive vertices form an independent set.
On a connected positive support of size $n$, extremality requires at least
$n-1$ independent tight equations.  An outside zero-coordinate inequality
is either strict or identically zero on that support, so contributes no
additional equation.  There is therefore at most one nontight positive
vertex.  There must be one unless the component is a single edge.  Every
other vertex is a leaf adjacent only to it, and its tight equation gives
the same value as the center.  Conversely the leaf equations show that
the indicator of such an induced star is extreme.  For the six-cycle the
only possibilities are edges and three-vertex paths.  The cone is pointed,
so these local indicators generate it.
Here we use the elementary fact that a nonnegative polyhedral cone is
generated by its extreme rays. Intersecting it with the hyperplane on
which the coordinate sum is one gives a compact polytope; its vertices
correspond to those rays, and every point is a convex combination of
the vertices.

Lift an occurrence of $A$ into either $P$ or $Q$, and an occurrence of
$B$ into either $U$ or $V$, splitting coefficients if necessary.  An edge
or three-vertex path of the six-cycle cannot contain both opposite
positions $A,B$, so these choices are independent.  The lifted motifs
are cube edges or L-shaped triples in a square face, and each retains
both $ab$ inequalities.  An edge indicator has at most one nonzero pair
curvature.  If this is the $ab$ curvature it is negative; otherwise assign
it according to the sign of its $ac$ or $bc$ curvature.
For an L lying in $x_k=t$ with missing corner $(s_i,s_j)$, its three
nonzero pair curvatures have signs
\[
 -(-1)^{s_i+s_j},\qquad-(-1)^{s_i+t},\qquad-(-1)^{s_j+t}.
\]
Their product is $-1$.  Since the $ab$ sign is negative, the $ac$ and
$bc$ signs agree.  Thus every lifted motif is either submodular, or becomes
submodular after complementing $c$.  Summing within these two groups gives
$F=S+R$ with $S(a,b,c)$ and $R(a,b,1-c)$ nonnegative submodular.
The star synthesis in Lemma~\ref{foundation:star} realizes each group
with a distinct hidden bit.

For completeness, the decomposition preserves the observable grid without
using rational ray coefficients.  The twelve defining nonnegative linear
functionals of the six-cycle cone are its six coordinates and six neighbor
slacks. Each is zero or one on each of the twelve local motifs:
on $C_6$, a vertex outside an edge or three-vertex-path motif has at most
one neighbor in it, and the within-motif neighbor slacks are zero or one.
In particular no vertex meets both ends of a motif edge, since $C_6$ has
no triangle.
At a nonzero feasible vector choose a motif vanishing on all currently
tight functionals.  One exists by the extreme-ray description: in a ray
decomposition every positive summand vanishes on every tight functional.
Subtract the motif times the least positive functional value among those
where that motif is one.  This keeps all inequalities, keeps all old tight
ones, and makes an additional one tight.  In at most twelve steps the
vector is zero.  Only addition, subtraction, comparison and minimum have
been used.  Splitting diagonal lifts by the amount remaining in $P,U$
and then $Q,V$ also uses only these operations.  Lemma~\ref{foundation:star}
places its plane constant wholly in one arm and introduces no division.
The full-network cap of Lemma~\ref{foundation:cap} then gives the cell bound.
Finally the bags $\{a,h_0,h_1\}$, $\{b,h_0,h_1\}$,
$\{c,h_0,h_1\}$, joined as a path, certify width two.
\end{proof}

\subsection{Strict faces and the central kernel}\label{dc:strict-section}

\begin{lemma}[Disagreement exchange]\label{dc:exchange}
Suppose \eqref{dc:strict} holds and $X,Y$ are any optimal full assignments
at two distinct even boundary rows.  Their two changed boundary vertices
belong to the same component of the subgraph induced by the vertices on
which $X$ and $Y$ differ.  Finite signed real factors are allowed.
\end{lemma}
\begin{proof}
Otherwise exchange $X,Y$ on the disagreement component containing just
one of those boundary vertices.  A factor inside that component exchanges
its two evaluations, a factor outside keeps them, and a crossing factor
also exchanges them because its outside endpoint agrees in $X,Y$.
The sum of full energies is unchanged.  The new boundary rows are the
two odd corners of the face, so this sum is at least their response sum,
contradicting \eqref{dc:strict}.  No sign assumption enters the identity.
\end{proof}

We recall the precise kernel supplied by Theorem~\ref{foundation:kernel}.
After minimizing hidden vertices of degree at most two and completing to
a same-vertex two-tree, either a visible pair is protected, or the reduced
clique tree has a central triangle.  The central triangle contains one
boundary vertex and two one-boundary arms, or is all hidden with three
one-boundary arms.  For a separator pair $u,v$ an arm with outer boundary
$a$ is, by Theorem~\ref{foundation:protected-pair}, a three-arm star on
$a,u,v$ plus its separator table and at most one direct table $a u$ or
$a v$.  Assign separator tables to the center once only.  All these
replacements preserve the entire conditional response on their three
terminals.  A bare arm with just $a u,a v$ is also allowed.

\begin{lemma}[The two separator exclusions]\label{dc:separator-exclusions}
A strict response has neither a protected visible pair nor a compatible
separator consisting of one boundary vertex and one hidden vertex.  In
the central kernel its repeated-hidden-separator alternatives are also
impossible.  Consequently its central triangle is all hidden and its
three arm separators are the three distinct triangle edges.
\end{lemma}
\begin{proof}
A three-arm star can be gauged so that all its arms are submodular.
Minimization preserves submodularity; undoing a visible gauge reverses
a pair's common weak sign or exchanges its two slices.  Thus a star has
one weak conditional sign for each visible pair.  Adding two visible
tables incident with a hub does not change the omitted pair's mixed
differences.  Such a compatible-hub response cannot satisfy
\eqref{dc:strict}.  The protected-pair theorem excludes a protected visible
pair immediately.

Suppose a protected pair $\{c,u\}$ separates $a,b$, with $u$ hidden.
Partition the components off this pair between two sides containing $a$
and $b$, and own the separator-only costs once. The edge $cu$ belongs to
the same-vertex two-tree completion used for this protected separator.
Each side together with $cu$ is a subgraph of that completion, and
therefore has treewidth at most two. Compress both conditionally by the
protected-pair theorem.
They meet just on $c,u$, with distinct new star bits.  At the even row
pairs $000,110$ and $011,101$, exchange forces $u$ to change, since $c$
is unchanged and otherwise the disagreement path cannot cross the
separator.  The four $(c,u)$ states are therefore distinct.  On four
even rows a balanced binary column distinct from $c$ is a literal of
$a$ or $b$.  After relabeling and a hidden gauge suppose it is $a$.
Restrict $u=a$ on all assignments.  The four selected even optima remain
available, and no response value decreases.  The $a$ side now has just
two distinct terminal arguments $a,c$, so its star minimizes into a
binary table $ac$.  The other side is a star on $a,b,c$ with one direct
table $bh$, $h\in\{a,c\}$, plus the $ac$ table.  These two visible
tables have common hub $h$.  The upper response still satisfies
\eqref{dc:strict}, contradicting the preceding paragraph.  In a
boundary-centered triangle with distinct separators, at least one
separator contains its central boundary: only one triangle edge does
not.  Cutting that separator gives exactly the excluded situation.

The remaining repeated-separator patterns, up to relabeling, are
(i) an all-hidden center with all three arms on $uv$;
(ii) an all-hidden center with arms on $uv,uv,uw$; and
(iii) a boundary-centered triangle with both arms on its hidden edge.
For a repeated hidden separator $uv$, the central kernel reduces to
a book: a table on $uv$ and three arms with outer boundaries $a,b,c$.
In case (ii), running intersection confines $w$ to the center and the
$uw$ arm: it cannot occur in either $uv$ arm. Thus the center together
with the $uw$ arm is a fragment whose only interface is its outer
boundary and $u,v$. Compress that whole fragment protecting $uv$.
The other two arms are untouched.  If all three separators are $uv$, the remaining central
vertex occurs only in the center and has degree two.  Minimize it exactly
into a nonnegative table on $uv$; this gives the same book directly.  For a
boundary-centered repeated separator, its central boundary is simply a
bare two-pair third arm.

In the resulting book, exchange makes the four selected $uv$ states
distinct; otherwise no changed boundary could reach another through the
unchanged separator.  Thus the two separator columns are distinct balanced
visible literals; call them $b,c$.  Restrict to those literals.  The
arms of outer $b,c$ now minimize into binary tables.  In the opposite arm
of outer $a$, suppose its star column were constant, or had a singleton
minority row.  Choose three even rows on which that column is constant.
Among them there are two cross-$a$ pairs: on one only separator $b$
changes, and on the other only separator $c$ changes.  A disagreement
path from $a$ cannot use the unchanged star bit, and must use its one
direct outer-to-hub edge.  That fixed hub would have to be both $b$ and
$c$, impossible.  Every other binary column on four rows is a visible
literal up to complement.  Restrict this star to its literal.  If the
opposite arm is bare no restriction is needed.  All remaining terms are
visible unary or binary tables.  This quadratic upper response preserves
the even values and raises only odd values, so still has strict even
faces; a quadratic has equal conditional mixed differences in the two
slices, a contradiction.
\end{proof}

\begin{lemma}[Claw restriction to a Sun upper response]\label{dc:claw-upper}
From a nonnegative rational width-two strict response $F$ one can obtain
a nonnegative literal Sun response $G$ with
\[
 G(e)=F(e)\ (e\in E),\qquad G(x)\geq F(x)\ (x\in O).
\]
Its hidden triangle is $u,v,w$, its six spokes are
$au,av,bv,bw,cw,cu$, and after an even boundary XOR and hidden gauges and
permutation its selected even witnesses are
\begin{equation}\label{dc:canonical-witness}
 000\mapsto000,\quad011\mapsto001,\quad
 101\mapsto100,\quad110\mapsto010.
\end{equation}
\end{lemma}
\begin{proof}
Use the distinct-separator central kernel just proved, choosing at each
even row a central optimizer and then a deterministic least local optimizer
in each arm.  Exchange implies that the four central states are distinct.
It also gives a useful collision rule: if two even rows have the same
state on an arm separator, their outer boundary bit agrees, since otherwise
its disagreement component cannot escape that arm.

Up to cube gauges and coordinate permutation, a four-point subset of the
three-cube has one of six induced shapes:
\[
\begin{array}{c|c}
\text{shape}&\text{representative}\\ \hline
\text{face}&000,001,010,011\\
\text{two disjoint edges}&000,001,110,111\\
\text{parity tetrahedron}&000,011,101,110\\
\text{three-vertex path and isolated vertex}&000,001,010,111\\
\text{four-vertex path}&000,001,011,111\\
\text{claw}&000,001,010,100
\end{array}
\]
For an elementary completeness argument, the induced cube graph has zero,
two, three or four edges.  Zero gives a parity tetrahedron; four gives a
face; three gives a claw or a path; two gives the two displayed alternatives.
One edge is impossible, because the two cube vertices nonadjacent to both
endpoints of an edge are themselves adjacent.  A hidden column on the four
rows is constant, a balanced visible literal, or has a singleton minority
row, which we call active.

First exclude the four-vertex path.  It has two active columns, of minority
rows $A,B$, and one balanced column $q$.  Injectivity forces $q(C)\ne q(D)$
on the other two rows, and hence $q(A)\ne q(B)$.  On the separator formed
by the active $A$ column and $q$, the half of $q$ not containing $A$
has equal separator states.  The collision rule forces that arm's outer
boundary to be $q$'s visible variable.  The separator formed by active
$B$ and $q$ forces another arm to have the same outer boundary, impossible.

For one active column and two distinct balanced columns, restrict the
balanced columns to their visible literals $b,c$.  The collision rule
forces the arms on the active--$b$ and active--$c$ separators to have
outer boundaries $b,c$.  They minimize into binary tables on the active
bit and $b$ or $c$.  Eliminate that active bit of degree two.  The last
arm is a star on $a,b,c$, with its one direct outer-to-hub table and the
separator table $bc$.  These direct pairs have the same hub, giving the
excluded compatible-hub upper response.  For the face shape, restrict
its constant column and its two distinct literals.  The two arms on
constant--literal separators reduce to unaries by the collision rule;
the remaining arm has the same compatible-hub form.  For two disjoint
edges, restrict the repeated literal columns to $b$ and the third to $c$.
The arm on the repeated separator has outer $b$ and reduces to a unary;
one other arm has outer $c$ and reduces to a binary table, leaving the
same compatible-hub form.  In each argument restrictions preserve the
selected even optima and can only raise odd values, so the inherited
strict faces give a contradiction.

In the parity tetrahedron all three central columns are distinct visible
literals.  Restrict them accordingly.  A supported arm whose outer variable
equals one separator literal minimizes into a visible binary table.  An
opposite arm has outer $a$ and separator literals $b,c$ after renaming.
Its star cannot be active or constant: on three rows where its bit is
constant, the two cross-$a$ pairs respectively change only $b$ and only
$c$ among the separator endpoints.  Exchange would force its sole direct
hub to be both endpoints.  Thus its star column is a visible literal;
restrict to it.  All arms now yield visible quadratic terms, again an
impossible strict quadratic upper response.

Only the claw remains.  Gauge its center to $000$ and its leaves to the
three unit states, labeling their rows $A,B,C$ and the center row $D$.
For a separator on active columns $A,B$, the other rows $C,D$ have the
same separator state. Their outer bits agree by the collision rule.
Write this outer visible bit as $o$. On the selected rows $A,B,C,D$,
the separator states are $(1,0),(0,1),(0,0),(0,0)$. Every visible
coordinate is balanced on $E$, so $o(C)=o(D)$ forces
$o(A)=o(B)\ne o(C)$. Thus the singleton class at the third local input
is exactly $o$ or its complement on these rows.
For an arm containing a star bit, its deterministic local optimizer also
agrees at $C,D$. On the three distinct local inputs, a binary column is,
up to complement, constant or has its singleton minority at $A$, $B$ or
the common input of $C,D$. These possibilities are respectively a constant,
the first separator endpoint, the second endpoint, or the outer visible
literal just identified.
Restrict the arm bit to the corresponding constant or literal globally.
All factor arities remain at most two.  A bare arm already consists of its
two outer spokes and has no arm bit to restrict; leave it unchanged.
Thus every arm uses just its separator and two outer spokes.
Nonnegativity remains, the four even optima remain,
and no other minimum decreases.  Doing this on three arms gives the Sun.
An even boundary XOR sends $D$ to $000$; permutations of the three hidden
bits align the other rows and the incidence with \eqref{dc:canonical-witness}.
\end{proof}

\begin{remark}\label{dc:upper-warning}
The restriction lemma asserts an upper response, not exact compression.
In general its odd values are strictly larger.  The next allocation is
therefore essential; preserving the four even witnesses alone is not a
proof of Theorem~\ref{dc:main}.
\end{remark}

\subsection{A capacity allocation and an exact Sun}\label{dc:flow-section}

In ordinary binary row order write the target as
\begin{equation}\label{dc:target}
 T=(p,U_c,U_b,x,U_a,y,z,t),\qquad L=x+y+z,
 \qquad (\lambda_a,\lambda_b,\lambda_c)=(x,y,z).
\end{equation}
The six weak even-face inequalities are
\begin{align}
 U_a+U_b&\geq p+z,&U_a+U_c&\geq p+y,&U_b+U_c&\geq p+x,
 \label{dc:weak-low}\\
 U_a+t&\geq y+z,&U_b+t&\geq x+z,&U_c+t&\geq x+y.
 \label{dc:weak-up}
\end{align}
Set
\begin{equation}\label{dc:ell}
 \ell_i=\max(0,U_i-p,t-\lambda_i),\qquad T_0=L-p.
\end{equation}
Consider nonnegative variables $\varphi_{ac},\varphi_{ab},\varphi_{ba},\varphi_{bc},\varphi_{cb},\varphi_{ca},P_u,P_v,P_w$ satisfying
\begin{align}
 P_u+P_v+P_w&=p,\label{dc:flow-p}\\
 x=\varphi_{ba}+\varphi_{ca}+P_w,\qquad y&=\varphi_{ab}+\varphi_{cb}+P_u,\qquad z=\varphi_{ac}+\varphi_{bc}+P_v,
 \label{dc:flow-leaves}\\
 u_a=\varphi_{ac}+\varphi_{ab}&\geq\ell_a,\qquad
 u_b=\varphi_{ba}+\varphi_{bc}\geq\ell_b,\qquad u_c=\varphi_{cb}+\varphi_{ca}\geq\ell_c.
 \label{dc:flow-demands}
\end{align}
The subscripts are easiest to follow in the transport table:
\[
\begin{array}{c|ccc|c}
 & a&b&c&\text{row sum}\\ \hline
 a&0&\varphi_{ab}&\varphi_{ac}&u_a\\
 b&\varphi_{ba}&0&\varphi_{bc}&u_b\\
 c&\varphi_{ca}&\varphi_{cb}&0&u_c\\ \hline
 \text{capacity}&x&y&z&L\\
 \text{unused capacity}&P_w&P_u&P_v&p
\end{array}
\]
The last two lines record column capacities and residuals, not additional
flow rows. Each row must send at least $\ell_i$, while the total amount
sent is $L-p$. The symbols $u_a,u_b,u_c$ here are row sums, not hidden
vertices. The residual order $P_w,P_u,P_v$ is fixed by the witness
energies in \eqref{dc:flow-leaves}.

For comparison with the natural labels of Section~\ref{rg:section-claw},
the same three columns have the following correspondence:
\[
\begin{array}{c|ccc}
 \text{transport column}&a&b&c\\
 \text{capacity}&x&y&z\\
 \text{residual}&P_w&P_u&P_v\\
 \text{hidden vertex not adjacent to that column}&w=z_1&u=z_2&v=z_3
\end{array}
\]

Denote this polytope by $\mathcal P$. The variables $\varphi_{ij}$ denote
off-diagonal transport entries, with first index the row and second index
the column. We call a point \emph{good} if also
\begin{equation}\label{dc:good}
 \min(\varphi_{ab}+P_u,\varphi_{ac}+P_v)\leq U_a,\quad
 \min(\varphi_{bc}+P_v,\varphi_{ba}+P_w)\leq U_b,\quad
 \min(\varphi_{ca}+P_w,\varphi_{cb}+P_u)\leq U_c.
\end{equation}

The demands and the good-point conditions play complementary roles.
For example, the energy formulas in Lemma~\ref{dc:constructor} show that
$u_a\geq U_a-p$ makes hidden state $000$ at boundary $100$ cost at least $U_a$,
while $u_a\geq t-x$ makes hidden state $001$ at boundary $111$ cost at least $t$.
A good baseline, say $\varphi_{ab}+P_u\leq U_a$, also allows the
nonnegative guard
\[
 k_{cu}=U_a-\varphi_{ab}-P_u.
\]
It makes hidden state $100$ at boundary $100$ cost exactly $U_a$.
Thus row demands prevent undershooting, and a selected affordable
baseline supplies an attaining state. The later full energy check
handles the remaining competitors.

\begin{lemma}[Capacity repair]\label{dc:capacity}
For nonnegative rational target data satisfying
\eqref{dc:weak-low}--\eqref{dc:weak-up}, nonemptiness of $\mathcal P$
implies existence of a good point.  If the target data lie on
$\delta\mathbb Z$, a good point can be chosen on that grid.
\end{lemma}
\begin{proof}
There are three steps. First we describe feasible row demands.
Next we repair the three baseline conditions simultaneously over the
rationals: at most one unit is bad, so it can be repaired without making
another bad. Finally we fix the attained branches and reroute their
lower bounds integrally. This last step, rather than the rational
segment argument, is what preserves the requested grid.

View the six $\varphi_{ij}$ as the off-diagonal entries of a
three-by-three transport table with rows and columns $a,b,c$.
Column capacities are $x,y,z$; row lower demands are
$\ell_a,\ell_b,\ell_c$; the total flow is $T_0$.
Column residuals are respectively $P_w,P_u,P_v$, with sum $p$.
Nonemptiness gives
\begin{equation}\label{dc:hall-base}
 \sum_i\ell_i\leq T_0,\qquad
 \ell_a\leq y+z,\quad\ell_b\leq x+z,\quad\ell_c\leq x+y.
\end{equation}

Call unit $a$ bad if both $\varphi_{ab}+P_u>U_a$ and $\varphi_{ac}+P_v>U_a$;
define the other bad units cyclically.  No two units can be bad, since
for example their respective second and first baselines obey
\begin{equation}\label{dc:disjoint-bad}
 (\varphi_{ac}+P_v)+(\varphi_{bc}+P_v)=z+P_v\leq z+p\leq U_a+U_b.
\end{equation}
The cyclic identities exclude the other two pairs.

We next construct a point good for a specified unit.  For $a$, the first
baseline is $\varphi_{ab}+P_u=y-\varphi_{cb}$.  Preassign
$q=(y-U_a)_+$ to edge $c\to b$.  A flow with this preassignment exists
if
\begin{equation}\label{dc:preassign}
 q\leq y,\qquad q\leq T_0-\ell_a-\ell_b,\qquad
 q\leq y+z-\ell_a.
\end{equation}
Here are all feasibility conditions after that preassignment.
The $b$-column capacity becomes $y-q$, the $c$-row lower demand becomes
$(\ell_c-q)_+$, and the required total becomes $T_0-q$.
For the bipartite graph with just the diagonal forbidden, a singleton
row sees the other two columns and any set of two or three rows sees
all columns.  Thus routing the residual lower demands requires precisely
their three singleton bounds and their total bound.  The unchanged
$b$ bound follows from \eqref{dc:hall-base}.  The $c$ bound follows
from $\ell_c\leq x+y$ and $q\leq y$.  The $a$ bound is the third
inequality of \eqref{dc:preassign}.  If $\ell_c\geq q$ the total
bound follows from \eqref{dc:hall-base}; otherwise it is the second
inequality of \eqref{dc:preassign}.  After satisfying the lower demands,
any unused column has an allowed incident row, and rows have no upper
bound.  Add flow until the prescribed total is reached, which is at most
the residual column capacity since $p\geq0$.

The first two inequalities in \eqref{dc:preassign} always hold:
$U_a\geq0$, and $U_a+U_c\geq p+y$ implies
$\ell_c\geq U_c-p\geq y-U_a$, whence
$T_0-\ell_a-\ell_b\geq\ell_c\geq q$.
The third holds whenever $\ell_a\leq U_a+z$.
The second baseline can likewise be made good whenever
$\ell_a\leq U_a+y$, by preassigning $(z-U_a)_+$ to edge $b\to c$.
At least one of these conditions holds.  Otherwise
$\ell_a>U_a+\max(y,z)$, so the defining maximum in
\eqref{dc:ell} gives $\ell_a=t-x$.
Using $\ell_b\geq U_b-p\geq z-U_a$ and
$\ell_c\geq t-z$ gives
\[
 \sum_i\ell_i\geq\ell_a+t-U_a>y+t.
\]
By \eqref{dc:hall-base}, $t<x+z-p$; but
$\ell_a=t-x>U_a+z$ gives $t>x+U_a+z\geq x+z$,
a contradiction.  A good-for-$a$ point therefore exists, and cyclically
so do good-for-$b$ and good-for-$c$ points.

Start with any point of $\mathcal P$.  If it is bad, it is bad for a
single unit $i$.  Move along the segment to a point good for $i$, and
stop when the first of that unit's two baselines reaches $U_i$.
Both its baselines are then at least $U_i$.  Another unit cannot be
bad there, because an identity such as \eqref{dc:disjoint-bad} would
sum one baseline at least $U_i$ and another strictly greater than its
$U_j$, a contradiction.  This is a simultaneous good point.  All data
and the first crossing parameter are rational.

The crossing need not preserve the input grid, so a second step is needed.
Choose one satisfied branch for each unit at that good point.  Using
\eqref{dc:flow-leaves}, these are exactly the edge lower bounds
\begin{align*}
 a:&\quad \varphi_{cb}\geq y-U_a\quad\hbox{or}\quad \varphi_{bc}\geq z-U_a,\\
 b:&\quad \varphi_{ac}\geq z-U_b\quad\hbox{or}\quad \varphi_{ca}\geq x-U_b,\\
 c:&\quad \varphi_{ba}\geq x-U_c\quad\hbox{or}\quad \varphi_{ab}\geq y-U_c.
\end{align*}
Preassign the positive parts of the three selected lower bounds.  Subtract
these assignments from column capacities, replace each residual row demand
by its positive part, and subtract their total from $T_0$.
The rational good point proves feasibility of this residual network.
Scale by $1/\delta$.  An augmenting-path flow algorithm, using minimum,
addition and subtraction, routes the integer row lower demands; rows
have no upper bounds, so fill further unused columns until the required
integer total is reached.  Rescaling gives a good grid-valued point.
This step depends only on target data, not on any source cells.
\end{proof}

\begin{samepage}
\paragraph{A numerical branch and integral rerouting.}
Take $(p,x,y,z)=(1,2,4,3)$, $(U_a,U_b,U_c)=(2,2,3)$ and $t=5$.
Thus $T=(1,3,2,2,2,4,3,5)$, the row lower demands are $(3,1,2)$,
and the required total is $T_0=8$. This table has weak but not strict
even faces: the slacks in \eqref{dc:weak-low}--\eqref{dc:weak-up} are
$(0,0,2;0,2,2)$. Lemma~\ref{dc:capacity} requires only weak faces.
The three good branches
\[
 \varphi_{ab}+P_u\leq2,\qquad
 \varphi_{bc}+P_v\leq2,\qquad
 \varphi_{ca}+P_w\leq3
\]
require respectively $\varphi_{cb}\geq2$, $\varphi_{ac}\geq1$,
and $\varphi_{ba}\geq-1$. Preassign the positive lower bounds,
namely two units on $c\to b$ and one on $a\to c$.
The residual column capacities are $(2,2,2)$, the residual row demands
are $(2,1,0)$, and the remaining total is five.
Send one unit each on $a\to b$, $a\to c$ and $b\to a$ to meet
the demands, then one more on $b\to a$ and one on $b\to c$ to
reach the total. Adding back the preassignments gives
\[
 (\varphi_{ij})=
 \begin{pmatrix}0&1&2\\2&0&1\\0&2&0\end{pmatrix},
 \qquad(P_w,P_u,P_v)=(0,1,0).
\]
The row sums are $(3,3,2)$, and the three selected baselines are
$(2,1,0)$, each no larger than its required $U_i$.
This is the grid-recovery step in miniature: after fixing the branches,
only integer lower-demand routing and filling unused capacity remain.
\end{samepage}

\begin{lemma}[Extracting capacity from an upper response]\label{dc:extract}
Let $G$ be a nonnegative literal Sun response with witnesses
\eqref{dc:canonical-witness}.  If a nonnegative target $T$ agrees with $G$
on $E$, is no greater on $O$, and satisfies weak even faces, then its
polytope $\mathcal P$ is nonempty.
\end{lemma}
\begin{proof}
Write a pair table with its scope and two-bit cell subscript, and let
$H_d(q)$ be the full Sun energy at boundary row $d$ and hidden state $q$.
Use the following explicit nonnegative sums of its actual cells:
\begin{align*}
 P_u&=(bv)_{00}+(bw)_{00}+(vw)_{00},&
 P_v&=(cw)_{00}+(cu)_{00}+(uw)_{00},\\
 P_w&=(au)_{00}+(av)_{00}+(uv)_{00},\\
 \varphi_{ac}&=(au)_{10}+(av)_{11}+(uv)_{01},&
 \varphi_{ab}&=(av)_{10}+(au)_{11}+(uv)_{10},\\
 \varphi_{ba}&=(bv)_{10}+(bw)_{11}+(vw)_{01},&
 \varphi_{bc}&=(bw)_{10}+(bv)_{11}+(vw)_{10},\\
 \varphi_{cb}&=(cw)_{10}+(cu)_{11}+(uw)_{10},&
 \varphi_{ca}&=(cu)_{10}+(cw)_{11}+(uw)_{01}.
\end{align*}
The four witness energies expand directly into
\eqref{dc:flow-p}--\eqref{dc:flow-leaves}.  For the row demands put
\begin{align*}
 R_a&=(au)_{00}+(av)_{00}+(au)_{11}+(av)_{11}
                         +(uv)_{01}+(uv)_{10},\\
 R_b&=(bv)_{00}+(bw)_{00}+(bv)_{11}+(bw)_{11}
                         +(vw)_{01}+(vw)_{10},\\
 R_c&=(cw)_{00}+(cu)_{00}+(cw)_{11}+(cu)_{11}
                         +(uw)_{01}+(uw)_{10}.
\end{align*}
The same cell expansion gives the six identities
\begin{align*}
 p+u_a-H_{100}(000)&=R_a,&x+u_a-H_{111}(001)&=R_a,\\
 p+u_b-H_{010}(000)&=R_b,&y+u_b-H_{111}(100)&=R_b,\\
 p+u_c-H_{001}(000)&=R_c,&z+u_c-H_{111}(010)&=R_c.
\end{align*}
Every $R_i$ is nonnegative.  For example
$U_a\leq G_{100}\leq H_{100}(000)$ and
$t\leq G_{111}\leq H_{111}(001)$ imply
$u_a\geq\max(0,U_a-p,t-x)=\ell_a$.
The other two rows follow from the other displayed identities.
\end{proof}

\begin{lemma}[Literal exact realization]\label{dc:constructor}
If the target \eqref{dc:target} satisfies
\eqref{dc:weak-low}--\eqref{dc:weak-up} and has a good point of
$\mathcal P$, it has an exact nonnegative Sun realization.
All cells lie in $[0,M]$, $M=\max T$, and the construction uses only
addition, subtraction, comparison and minimum on the target and flow.
\end{lemma}
\begin{proof}
Give the six spokes $au,av,bv,bw,cw,cu$ tables of the form
$[00,01,10,11]=[0,k_e,s_e,0]$, with
$(s_{au},s_{av},s_{bv},s_{bw},s_{cw},s_{cu})=(\varphi_{ac},\varphi_{ab},\varphi_{ba},\varphi_{bc},\varphi_{cb},\varphi_{ca})$.
Choose one satisfied branch in each part of \eqref{dc:good} and set
\begin{align*}
 \varphi_{ab}+P_u\leq U_a &: \ k_{cu}=U_a-\varphi_{ab}-P_u,\quad k_{bv}=M;\\
 \varphi_{ac}+P_v\leq U_a &: \ k_{bv}=U_a-\varphi_{ac}-P_v,\quad k_{cu}=M;\\
 \varphi_{bc}+P_v\leq U_b &: \ k_{av}=U_b-\varphi_{bc}-P_v,\quad k_{cw}=M;\\
 \varphi_{ba}+P_w\leq U_b &: \ k_{cw}=U_b-\varphi_{ba}-P_w,\quad k_{av}=M;\\
 \varphi_{ca}+P_w\leq U_c &: \ k_{bw}=U_c-\varphi_{ca}-P_w,\quad k_{au}=M;\\
 \varphi_{cb}+P_u\leq U_c &: \ k_{au}=U_c-\varphi_{cb}-P_u,\quad k_{bw}=M.
\end{align*}
Exactly one line in each consecutive pair is used, including ties by
either choice.  All chosen guards belong to $[0,M]$; all $s_e,P_i$
do also by the leaf and center equations.

Put $r_w=\varphi_{bc}+\varphi_{cb}$, $r_u=\varphi_{ac}+\varphi_{ca}$, $r_v=\varphi_{ab}+\varphi_{ba}$.
If some $r_i\leq t$, choose one such index, put $g_i=t-r_i$ and the
other two $g$'s equal to $M$.  If all $r_i>t$, choose any nonnegative
$g_u+g_v+g_w=t$, for example $(t,0,0)$.  In either case
\begin{equation}\label{dc:central-guards}
 r_i+g_i\geq t,\qquad Q:=g_u+g_v+g_w\geq t,
\end{equation}
and one of these four inequalities is an equality.  Use central tables
\[
 uv=[P_w,0,0,g_w],\qquad vw=[P_u,0,0,g_u],\qquad
 uw=[P_v,0,0,g_v].
\]
The central bag $\{u,v,w\}$ with bags $\{a,u,v\}$,
$\{b,v,w\}$, $\{c,u,w\}$ attached to its edges certifies width two.

Here is the full energy verification.  At boundary $(a,b,c)$ the eight
hidden-state energies are
\begin{align*}
 H(000)&=p+a u_a+b u_b+c u_c,\\
 H(100)&=P_u+a\varphi_{ab}+b u_b+c\varphi_{cb}+(1-a)k_{au}+(1-c)k_{cu},\\
 H(010)&=P_v+a\varphi_{ac}+b\varphi_{bc}+c u_c+(1-a)k_{av}+(1-b)k_{bv},\\
 H(001)&=P_w+a u_a+b\varphi_{ba}+c\varphi_{ca}+(1-b)k_{bw}+(1-c)k_{cw},\\
 H(110)&=g_w+b\varphi_{bc}+c\varphi_{cb}+(1-a)(k_{au}+k_{av})
                       +(1-b)k_{bv}+(1-c)k_{cu},\\
 H(101)&=g_v+a\varphi_{ab}+b\varphi_{ba}+(1-a)k_{au}+(1-b)k_{bw}
                       +(1-c)(k_{cw}+k_{cu}),\\
 H(011)&=g_u+a\varphi_{ac}+c\varphi_{ca}+(1-a)k_{av}+(1-b)(k_{bv}+k_{bw})
                       +(1-c)k_{cw},\\
 H(111)&=Q+(1-a)(k_{au}+k_{av})+(1-b)(k_{bv}+k_{bw})
                       +(1-c)(k_{cw}+k_{cu}).
\end{align*}
They are expansions of the nine displayed tables, so account for all
64 full assignments.  Put $d_i=p+u_i-U_i\geq0$.
Summing the six face inequalities gives
$U_a+U_b+U_c+t\geq p+L$, hence
\begin{equation}\label{dc:d-sum}
 d_a+d_b+d_c\leq p+t.
\end{equation}
The upper-face inequalities and flow equations give
\begin{equation}\label{dc:d-guards}
 d_a-P_w\leq t-r_w\leq g_w,\quad
 d_b-P_u\leq t-r_u\leq g_u,\quad
 d_c-P_v\leq t-r_v\leq g_v.
\end{equation}
For example the first left difference is
$d_a-P_w-t+r_w=y+z-U_a-t\leq0$.

If an assignment uses an unchosen guard $M$, nonnegativity makes its
energy at least $M$, so it cannot lower its required boundary value.
It may tie when that value is $M$; it is not a forbidden assignment.
For all other assignments it suffices to check four boundary types,
since the table equations and inequalities are cyclic in $a,b,c$.

At $000$, hidden $000$ attains $p$.  A singleton using only chosen
guards has energy respectively
$U_a+U_c-y$, $U_a+U_b-z$, or $U_b+U_c-x$, all at least $p$ by
\eqref{dc:weak-low}.  A hidden double or triple uses both alternative
guards of at least one unit and hence an unchosen guard.

At $011$, hidden $001$ attains $x$.  Hidden $000$ has energy
$L-u_a\geq x$ because $u_a\leq y+z$.
A competing singleton using only chosen guards has energy $U_c+u_b$
or $U_b+u_c$, at least $U_b+U_c-p\geq x$.
Hidden $110$, if it uses only chosen guards, has energy
$U_b+U_c-p+P_w+g_w\geq x$.
Hidden $101$ has energy $g_v+\varphi_{ba}+U_c-\varphi_{cb}-P_u\geq x$
by \eqref{dc:d-guards}; hidden $011$ has
$g_u+\varphi_{ca}+U_b-\varphi_{bc}-P_v\geq x$ for the same reason.
For hidden $111$, its only-guard expression is at least $x$ precisely
when $Q\geq d_b+d_c-p$, which follows from
\eqref{dc:d-sum} and $Q\geq t$.

At $100$, hidden $000$ has energy $p+u_a\geq U_a$.
The selected $a$ branch makes hidden $100$ or $010$ attain $U_a$.
The opposite singleton, when using only chosen guards, has energy
$u_a+U_b+U_c-x\geq U_a$.
Hidden $110$ and $111$ use both alternatives of unit $a$.
The other doubles, if they use only chosen guards, have energies
\[
 U_a+U_b+U_c+g_v+P_v-p-x,
 \qquad U_a+U_b+U_c+g_u+P_u-p-x,
\]
both at least $U_a$ by $U_b+U_c\geq p+x$.

At $111$, hidden $000$ has energy $L\geq t$, since
$t\leq x+u_a\leq L$.
The singleton energies are $y+u_b,z+u_c,x+u_a$, all at least $t$ by
the row demands.  The double and triple energies are
$r_w+g_w,r_v+g_v,r_u+g_u,Q$.  Conditions
\eqref{dc:central-guards} bound them below by $t$ and make one equal.
These checks prove all eight response values.  No division was used.
\end{proof}

\subsection{Completing compression and testing a table}\label{dc:completion-section}

\begin{proof}[Proof of Theorem~\ref{dc:main}]
Lemma~\ref{dc:majority} splits the source response into two exhaustive
branches, including equality cases.  A nonswitching pair is handled by
Lemma~\ref{dc:nonswitch}.  Otherwise orient the strict faces toward $E$.
Lemma~\ref{dc:claw-upper} supplies a literal Sun upper response after an
even boundary XOR and hidden relabeling.  The target has the same even
values and no larger odd values, so Lemma~\ref{dc:extract} supplies a
point of its basic flow polytope.  Lemma~\ref{dc:capacity} makes it good
on the chosen observable grid, and Lemma~\ref{dc:constructor} gives the
exact target with three hidden bits, nine displayed pair tables and cells
bounded by $\max F$.  Undo the visible relabeling.  If no grid was
specified, the rational entries themselves lie on a common rational grid.

For sharpness take
\begin{equation}\label{dc:sharp-example}
 F_*=(3,5,5,3,5,3,3,5).
\end{equation}
Its realization can be read directly from the constructor, without a
numerical search.  Set $p=x=y=z=3$, $U_a=U_b=U_c=t=5$,
$\varphi_{ac}=\varphi_{ab}=\varphi_{ba}=\varphi_{bc}=\varphi_{cb}=\varphi_{ca}=1$, and $P_u=P_v=P_w=1$.
All row demands are $2$ and all three minimum baselines are $2$.
Choose the first branch for every unit.  The spoke guards in the order
$au,av,bv,bw,cw,cu$ are $(5,3,5,3,5,3)$;
the central tables are
\[
 uv=[1,0,0,3],\qquad vw=[1,0,0,5],\qquad uw=[1,0,0,5].
\]
Each spoke is $[0,k_e,1,0]$.  Lemma~\ref{dc:constructor} proves this
literal Sun has response \eqref{dc:sharp-example}.
For a concrete check, list hidden states in lexicographic order
$000,001,010,011,100,101,110,111$. The displayed cells give
\[
\begin{array}{c|rrrrrrrr}
 \text{boundary}\ /\ \text{hidden}&000&001&010&011&100&101&110&111\\ \hline
 000&3&9&9&21&9&21&19&37\\
 001&5&5&11&17&7&13&17&29
\end{array}
\]
The column headings are hidden states. Thus the even row $000$ has
its unique minimum at hidden state $000$, whereas the odd row $001$
has two minimizing states. For the latter row, hidden state $001$
uses three nonzero cells, $(uv)_{00}=1$, $(cu)_{10}=1$ and
$(bw)_{01}=3$, whose sum is $5$. This is an illustration of the
constructor; Lemma~\ref{dc:constructor} supplies the all-row proof.

Every strict face gap of $F_*$ is $5+5-3-3=4$.
The strict resource obstruction, Theorem~\ref{rg:lower}, excludes fewer
than three hidden bits and fewer than nine pair scopes in all width-two
presentations, including finite signed real competitors.
\end{proof}

\begin{corollary}[A sharp resource-error barrier]\label{dc:barrier}
Let $f:\{0,1\}^3\to\mathbb R$ have strict even faces, and let $g>0$
be the least of its six face gaps
$f(o)+f(o')-f(e)-f(e')$.  Every finite signed-real pairwise response $q$
of ordinary treewidth at most two presented with at most two hidden bits
\emph{or} at most eight genuine pair scopes satisfies
\[
 \lVert f-q\rVert_\infty\geq g/4.
\]
The same bound holds for the infimum over either resource-constrained
class.  The target $f$ need not itself be width-two realizable.
The constant $1/4$ is sharp.
\end{corollary}
\begin{proof}
Changing each entry by at most $\varepsilon$ changes a face gap by at
most $4\varepsilon$.  If $\lVert f-q\rVert_\infty<g/4$, all six face
gaps of $q$ remain strictly positive.  Theorem~\ref{rg:lower} excludes
both stated resource budgets, a contradiction.  Taking an infimum
preserves the lower bound without requiring an optimal approximant.
For $F_*$ in \eqref{dc:sharp-example}, every face gap is four.  The
constant response $q=4$, realized by its nonnegative nullary cost with
no hidden variables or pair scopes, has error one.  Thus equality is
attained in this example under either restriction, proving sharpness.
\end{proof}

The construction also yields a response-table criterion.  Its necessity
is derived from the graph reduction above; it is not a classification
assumed in the proof of that reduction.

\begin{lemma}[One center capacity]\label{dc:scalar-capacity}
Let a nonnegative table \eqref{dc:target} satisfy the majority inequalities
and weak even faces.  Its polytope $\mathcal P$ is nonempty if and only if
\begin{equation}\label{dc:capacity-scalar}
 \sum_{i=a,b,c}\max(0,U_i-p,t-\lambda_i)\leq L-p.
\end{equation}
When this condition holds, the table has the exact grid-preserving Sun
realization of Lemma~\ref{dc:constructor}.
\end{lemma}
\begin{proof}
Necessity follows by summing the row lower bounds; total off-diagonal
flow is $L-p$.  Conversely \eqref{dc:capacity-scalar} implies $p\leq L$.
The majority inequalities at $t$ and $U_i$ give respectively
$t\leq L$ and $U_i\leq p+L-\lambda_i$.
Hence $\ell_i\leq L-\lambda_i$, the singleton row-subset bounds in
the off-diagonal transport graph.  Any two rows see all columns; their
total lower demand is at most the full row demand, which by
\eqref{dc:capacity-scalar} is at most $L-p\leq L$.
Thus all lower demands can be routed.  Fill unused columns through
any allowed row until the total is $L-p$.  This gives a basic flow.
Apply Lemmas~\ref{dc:capacity} and \ref{dc:constructor}.
\end{proof}

For $d\in E$ let $f_d(q)=f(q\xor d)$ and write $e_a=100$,
$e_b=010$, $e_c=001$.  Define the scalar
\begin{align}
 \kappa_d(f)={}&f(d)-\sum_{i=a,b,c}f(d\xor(111\xor e_i))
 \label{dc:kd}\\
 &+\sum_{i=a,b,c}\max\left(0,\ f(d\xor e_i)-f(d),\
 f(d\xor111)-f(d\xor(111\xor e_i))\right).\nonumber
\end{align}

\begin{theorem}[Table-only recognition and synthesis]\label{dc:criterion}
Let $f:\{0,1\}^3\to\mathbb Q_{\geq0}$.  It is the response of a
nonnegative rational network of ordinary treewidth at most two if and
only if it satisfies the majority inequalities and one of the following
exhaustive conditions:
\begin{enumerate}
\item some pair has conditional mixed differences of the same weak sign;
\item after orienting strict faces toward $E$,
$\min_{d\in E}\kappa_d(f)\leq0$.
\end{enumerate}
The proof gives a realization using at most three hidden bits and nine
pair scopes on any rational grid containing $f$, with cells at most
$\max f$.
\end{theorem}
\begin{proof}
The orientation in (2) does not affect the test. For $h\in E$, direct
substitution in \eqref{dc:kd} gives
$\kappa_d(f_h)=\kappa_{d\xor h}(f)$, so an even XOR permutes the four
tested scalars. Any two boundary complementations orienting the preferred
parity toward $E$ differ by such an even XOR.

In the first branch Lemma~\ref{dc:nonswitch} proves sufficiency, with no
graph premise.  In the second, each $\kappa_d\leq0$ is exactly
\eqref{dc:capacity-scalar} for the bank $f_d$, so the scalar-capacity
lemma proves sufficiency and the grid/cell bounds.  Conversely a network
response is nonnegative and satisfies Lemma~\ref{dc:majority}.
If it is strict, Lemma~\ref{dc:claw-upper} makes one of its four even
rows the claw center.  In that bank Lemma~\ref{dc:extract} gives a
basic flow, forcing \eqref{dc:capacity-scalar} and thus
$\kappa_d(f)\leq0$.
\end{proof}

The resulting fixed-size synthesis procedure is particularly simple.
Test the majority inequalities and the signs.  A nonswitching table uses
the twelve-motif peeling argument.  A strict table tests the four scalars
\eqref{dc:kd}.  For a passing bank, try the eight choices of one branch
per unit in \eqref{dc:good}; after preassigning the corresponding three
edge lower bounds, route the residual lower demands as in
Lemma~\ref{dc:capacity}.  One of these eight choices succeeds by that
lemma.  These are constant-size transport problems implementing an
analytical capacity theorem, not a census or a precomputed cone catalogue.
The test retains the absolute baseline; it does not characterize signed
tables by first discarding a constant.

\begin{corollary}[Finite real-cost existence]\label{dc:real}
The existence and cell-cap conclusions of Theorem~\ref{dc:main} hold for
finite nonnegative real source cells, with finite nonnegative real output
cells.  This asserts mathematical existence, not an exact-real software
interface or an unconditional discrete grid for arbitrary real data.
\end{corollary}
\begin{proof}
If the source has $m$ primitive factors, approximate every cell by
nonnegative rationals with error at most $1/n$, keeping the same graph.
Each full energy, and therefore each boundary minimum, changes by at
most $m/n$.  Its rational response $F_n$ converges uniformly to $F$,
and $M_n=\max F_n$ converges to $M=\max F$.
Apply the rational theorem.  Label its at most three hidden bits by the
same fixed labels, padding unused ones if necessary.  There are only
finitely many graphs on the six labeled vertices with at most nine
pair scopes and width at most two.  A subsequence therefore has a fixed
graph.  The constructed costs are packed in its at most nine pair tables,
each cell in $[0,M_n]$; zero tables may be retained as templates.
A further subsequence converges cellwise in a fixed compact box.
The limit cells belong to $[0,M]$.  For each boundary row, the response
is the minimum of finitely many continuous finite sums, hence the limit
response is exactly $F$.  The fixed width-two completion still certifies
the limit graph, whose genuine scopes can only decrease.
\end{proof}

\begin{remark}[Scope of the result]\label{dc:scope}
Nonnegativity is used in the majority inequality, the Sun capacity
extraction and the finite cap.  The signed-real lower-bound competitors
in Theorem~\ref{dc:main} do not imply a nonnegative upper realization of
an unshifted signed table.  Arbitrary real observable values need not
lie on any common positive discrete grid.  The grid theorem concerns a
supplied rational grid containing the eight observable values; it need
not contain every source cell.  Finally, none of these arguments claims
uniqueness of odd-row optimizers or of the factor cells.
\end{remark}

\section{The strict resource obstruction}\label{rg:section-lower}

The obstruction that makes the compression bound sharp is expressed entirely
in terms of six observable face sums. It requires neither an ordering of the
individual entries nor a common level separating the two parity classes.
Write
\[
 E=\{000,011,101,110\},\qquad O=\{001,010,100,111\}.
\]
We use bitwise addition for Boolean rows. A response has \emph{strict even
faces} if, for each coordinate $i$ and bit $b$,
\begin{equation}\label{rg:strict-faces}
 \gamma_{i,b}:=\sum_{o\in O:o_i=b}F(o)
                  -\sum_{e\in E:e_i=b}F(e)>0.
\end{equation}
Equivalently, for any two distinct even rows $e,f$, the two other corners
$o,o'$ of their square face satisfy $F(e)+F(f)<F(o)+F(o')$.
Their opposite-face sums have the common value
\begin{equation}\label{rg:face-total}
 S=\gamma_{i,0}+\gamma_{i,1}
   =\sum_{o\in O}F(o)-\sum_{e\in E}F(e)>0.
\end{equation}
One visible complementation changes an odd preferred parity class into the
even one. All results below therefore have the corresponding odd-oriented
version.

The graph in this section is the \emph{genuine graph}: repeated and reversed
pair tables have been aggregated, loops have been made unary, and a pair
whose aggregate mixed difference vanishes has been split into unaries and
a constant. Nullary and unary terms are retained and uncharged. In
particular, a scope is one unordered variable pair, rather than one summand
in an expansion of its table. The exact normalization in the conventions
section preserves every complete-assignment energy and its absolute
baseline. A graph displayed as an upper template may have nongenuine edges;
their presence only supplies an upper bound on its genuine scope count.

\begin{theorem}[Strict resource obstruction]\label{rg:lower}
Let a finite Boolean pairwise presentation have three distinct boundary
variables, ordinary treewidth at most two, and finite signed real cells.
If its response satisfies \eqref{rg:strict-faces}, it has at least three
nonisolated hidden variables and at least nine genuine binary scopes.
Both bounds are attained by the same presentation with nonnegative integer
cells.
\end{theorem}

We first give the argument for nonnegative rational cells. Its only imported
response theorem is the protected-pair theorem
(Theorem~\ref{foundation:protected-pair}). The signed-real extension of
both the lower bound and the equality graph is proved at the end of
Section~\ref{rg:section-rigidity}. That transfer concerns the graph;
the real optimizer statement has its separate proof in
Section~\ref{rg:section-claw}.

\subsection{Exchange and the protected-pair consequence}

Choose any full optimizing assignment at each even boundary row. For two
such assignments $X,Y$, let $D$ be the set of vertices on which their bits
differ. If $C$ is a connected component of the subgraph induced by $D$,
interchange the two assignments on $C$. The sum of their energies is
unchanged. For an edge within $C$ the two chosen cells are interchanged;
for an edge leaving $C$ its other endpoint is outside $D$, and the same
statement holds. Unaries and the nullary term also preserve their sum.
Consequently, the two changed boundary variables of any even face pair
must lie in the \emph{same} disagreement component. Otherwise exchanging
the component containing just one of them produces the two odd rows and
gives
\begin{equation}\label{rg:exchange}
 F(o)+F(o')\leq H(X')+H(Y')=H(X)+H(Y)=F(e)+F(f),
\end{equation}
contrary to strictness. This identity uses no sign condition on cells and
does not assert that a preferred row individually minimizes a coordinate.

A restriction retaining the four selected even optimizers has a response
$F'$ with
\begin{equation}\label{rg:upper-restriction}
 F'(e)=F(e)\quad(e\in E),\qquad F'(x)\geq F(x)\quad(x\in\{0,1\}^3).
\end{equation}
It therefore preserves all six strict inequalities. Fixing a selected
constant hidden column is one such restriction. Equating a hidden bit to
an adjacent boundary bit, or to its complement, is another whenever this
relation holds in all four selected optimizers. The latter operation
contracts an actual edge, so ordinary treewidth does not increase. We will
also use a zero table on an explicitly specified width-two completion
edge before contracting it. We never contract a nonadjacent copy relation
without such a completion.

\begin{lemma}[No compatible boundary pair]\label{rg:no-pair}
Under \eqref{rg:strict-faces}, no pair of boundary vertices can be added
while keeping ordinary treewidth at most two. In particular, the genuine
graph has no boundary--boundary edge, and no same-vertex width-two
completion has one.
\end{lemma}
\begin{proof}
The protected-pair theorem represents the response by one hidden star
and direct boundary pairs at one endpoint of the compatible pair. The
boundary pair opposite that endpoint has no direct factor. Its two
conditional mixed differences have one common weak sign, as follows
directly from the star algebra. After removing terms separable in that
pair, its two-variable slices are
$\phi(\tau+\alpha\xi_i+\beta\xi_j)$, where
$\phi(\tau)=\min(0,\tau)$ and the third boundary value only changes
$\tau$. Concavity gives
\[
 \phi(\tau+\alpha+\beta)+\phi(\tau)-\phi(\tau+\alpha)-\phi(\tau+\beta)
 \begin{cases}\leq0,&\alpha\beta\geq0,\\ \geq0,&\alpha\beta\leq0.\end{cases}
\]
For example, for $\alpha,\beta\geq0$ this says that an increment of the
concave function over length $\alpha$ decreases as its starting point
increases by $\beta$; the other signs follow by translating or reversing
one increment. The sign is independent of $\tau$. But \eqref{rg:strict-faces} makes the two
conditional differences of \emph{every} pair strictly opposite in sign.
This is a contradiction.
\end{proof}

\begin{lemma}[Two hidden bits are insufficient]\label{rg:two-hidden}
A width-two response with strict even faces cannot have at most two hidden
variables.
\end{lemma}
\begin{proof}
By Lemma~\ref{rg:no-pair}, there is no boundary pair. The four chosen even
optimizers have distinct complete hidden states: if two were equal, the
two changed boundary vertices would be isolated from one another in their
disagreement graph, violating \eqref{rg:exchange}. This already excludes
zero or one hidden bit. With two hidden bits, the four selected states
exhaust their square. Each hidden column is balanced on $E$. The six
balanced binary columns on four rows are exactly the three visible
coordinate columns and their complements. Replace each hidden variable
by its corresponding visible literal on every row. This restriction need
not preserve width, and no width assertion is required here. The resulting
energy $Q$ is a visible quadratic: every original factor still depends on
at most two visible coordinates. It agrees with $F$ on $E$, is at least
$F$ on $O$, and hence has strict even faces. Summing its six face
inequalities yields $\sum_E Q<\sum_O Q$. A Boolean polynomial of degree at
most two has equal sums on the two parity classes, since the alternating
sum of each constant, unary or binary monomial vanishes. This contradiction
proves the lemma.
\end{proof}

\subsection{Two small graph obstructions}

\begin{lemma}[The fan obstruction]\label{rg:fan}
No response supported on the following allowed graph has strict even
faces. Its hidden vertices are $u,v,w$, its boundary vertices are $a,b,d$,
and its allowed edges are
\begin{equation}\label{rg:fan-edges}
 uv,vw,au,av,bu,bv,bw,dv,dw.
\end{equation}
Allowed edges may carry zero or separable tables.
\end{lemma}
\begin{proof}
The bags $\{v,a,u\},\{v,u,b\},\{v,b,w\},\{v,w,d\}$ in a path form a
width-two decomposition. Classify the selected column of $v$ on the four
even rows. If it is constant, fix it and minimize $u,w$ separately. The
remaining response is $A(a,b)+D(b,d)$ plus unary and constant terms: a
visible quadratic. It still has strict faces by
\eqref{rg:upper-restriction}, contradicting the parity-sum argument above.
If the column is balanced, it is a visible literal. All three possible
copy edges from $v$ to that boundary belong to the allowed graph.
Contract the appropriate edge, inserting its zero table if absent. This
leaves a width-two strict response with two hidden bits, contrary to
Lemma~\ref{rg:two-hidden}.

Thus $v$ has a one-versus-three column. Complement $v$ so its rare value is
one, and complement the visible coordinates by that rare even row so that
the row becomes $000$. The selected $v$ values are now one at $000$ and
zero at $011,101,110$. Compare $011$ with $101$, and then $011$ with
$110$. In each comparison $a$ changes and $v$ does not. If $u$ did not
change, the boundary $a$ would be isolated in the disagreement graph,
contradicting \eqref{rg:exchange}. Complementing $u$ if needed, its selected
values therefore equal $a$ on those three nonzero even rows. If $u=0$ also
at $000$, its selected column would be $a$ everywhere, and contraction of
the allowed edge $au$ would again contradict Lemma~\ref{rg:two-hidden}.
Hence $u=1$ at $000$. The same comparisons at the other end of the fan
show, after a possible hidden complementation, that $w=d$ on the three
nonzero rows and $w=1$ at $000$.

The selected hidden states at rows $011,110$ are consequently
$(u,v,w)=(0,0,1),(1,0,0)$. Their differing vertices are exactly
$a,u,d,w$; $b,v$ are fixed. No edge of \eqref{rg:fan-edges} joins
$\{a,u\}$ to $\{d,w\}$. Exchanging the first component gives odd rows
$111,010$ and preserves the two-energy sum, contradicting the strict face
at $b=1$.
\end{proof}

\begin{lemma}[Duplicate ears]\label{rg:duplicate}
Two degree-two boundaries cannot have the same genuine hidden-neighbor
pair in a width-two strict-face presentation, regardless of hidden count.
\end{lemma}
\begin{proof}
Call the boundaries $a,b$ and their common neighbors $u,v$. There are no
boundary pairs by Lemma~\ref{rg:no-pair}. The selected $(u,v)$ states on
the four even rows are distinct. Otherwise two rows with the same state
would differ at at least one of $a,b$, and that changed boundary would be
isolated in the disagreement graph. Thus all four $(u,v)$ states occur.
As functions on this square, the selected $a,b$ columns are balanced and
their joint outputs cover all four $(a,b)$ pairs. A balanced Boolean
function on two bits is a signed literal, XOR, or its complement.

If one is a literal, say $a=u$ or $1-u$, contract the actual edge $au$.
The genuine edge $bu$ becomes a genuine boundary pair $ba$. Its mixed
difference cannot cancel: there was no boundary pair before contraction,
and $bu$ is the only factor that becomes a $ba$ factor. This strict
width-two response contradicts Lemma~\ref{rg:no-pair}. If neither column
is a literal, both are XOR or its complement. Their joint output then has
only two values, contradicting the four outputs already obtained.
\end{proof}

\subsection{Three hidden vertices and the nine-scope minimum}

We use two elementary facts about 2-trees. Every graph of treewidth at most
two on at least three vertices has a same-vertex 2-tree completion; a
2-tree on $n$ vertices has $2n-3$ edges. The neighbors of any vertex of a
2-tree induce a tree. For the latter statement, start with a triangle and
add degree-two vertices on edges: adding a new neighbor of a fixed old
vertex adds one leaf to its neighbor tree. These facts concern ordinary
treewidth and do not require the boundary to lie in a common bag.

\begin{lemma}[Three-hidden Sun]\label{rg:three-sun}
A width-two presentation with exactly three hidden vertices and strict
even faces has the full genuine Sun graph: a hidden triangle with one
degree-two boundary ear on each distinct triangle edge.
\end{lemma}
\begin{proof}
A hidden vertex of degree zero, one or two can be minimized out exactly.
In degree two at most one neighbor pair is introduced, and the new graph
is a subgraph of an edge-contraction minor. This would leave at most two
hidden vertices, contradicting Lemma~\ref{rg:two-hidden}. Hence all hidden
degrees are at least three. An isolated boundary is excluded by
\eqref{rg:exchange}. If boundary $a$ were a leaf with neighbor $u$, the
same exchange requires $u$ to change for every selected even pair on which
$a$ changes. The two $a=0$ rows thus have a common $u$ value and the two
$a=1$ rows its complement. Contraction of this actual copy edge retains
all selected even optimizers and leaves two hidden bits, again impossible.
Every boundary degree is at least two.

Complete the six-vertex graph to a 2-tree $T$. Its boundaries are independent
by Lemma~\ref{rg:no-pair}. Each boundary's neighbors form a connected
hidden tree, so they lie in one component of the hidden-induced graph
$T_H$. Replacing each boundary segment of a path in $T$ by a path through
its hidden neighbor tree shows that $T_H$ is connected. On three vertices
it is a path or a triangle.

If $T_H$ is a path $u-v-w$, its two edges leave seven boundary--hidden
edges, since $T$ has nine edges in total. Boundary degrees are therefore
$3,2,2$. The degree-three boundary meets all hidden vertices. Each hidden
endpoint has degree at least three already in the genuine graph, so the
two degree-two ears must occupy the two distinct hidden path edges. The
allowed completion is exactly the fan of Lemma~\ref{rg:fan}, a
contradiction.

If $T_H$ is a triangle, all boundaries have degree exactly two, in both
$T$ and the genuine graph. Their neighbor pairs are distinct by
Lemma~\ref{rg:duplicate}; thus they occupy the three different hidden
edges. If one hidden edge, say $uw$, were nongenuine, call its boundary ear
$b$ and the ears on $uv,vw$ respectively $a,d$. The genuine graph is
contained in the allowed fan \eqref{rg:fan-edges}: the zero edge $bv$ may
be added in that fan. Lemma~\ref{rg:fan} again gives a contradiction.
All nine Sun edges are therefore genuine.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rg:lower} for nonnegative rational cells]
Only the nine-scope assertion remains. Suppose any strict-face width-two
presentation had at most eight genuine scopes, and choose one with
lexicographically smallest pair $(m,h)$ of genuine scope and hidden counts.
This minimum ranges over such presentations and their responses; it does
not require the response to be fixed. Minimize isolated hidden variables
into the constant. A hidden vertex of degree at most two can then be
eliminated exactly, reducing $m$. A boundary leaf has the selected actual
copy relation just proved and can be contracted, reducing $m$ and
preserving strictness. Both operations contradict minimality. An isolated
boundary is excluded by \eqref{rg:exchange}. Boundaries therefore have
degree at least two and hidden vertices degree at least three. Lemma~\ref{rg:no-pair} excludes boundary pairs. Hence
\[
 3h+6\leq 2m\leq16.
\]
Lemma~\ref{rg:two-hidden} gives $h\geq3$, so $h=3$.
Lemma~\ref{rg:three-sun} now forces nine genuine edges, the contradiction.

For simultaneous attainment, use boundaries $a,b,c$, hidden vertices
$u,v,w$, and the following tables in cell order $00,01,10,11$:
\[
\begin{array}{c|ccc}
\text{scope}&au&av&bv\\\hline
\text{table}&(0,5,1,0)&(0,3,1,0)&(0,5,1,0)\\[2pt]
\text{scope}&bw&cw&cu\\\hline
\text{table}&(0,3,1,0)&(0,5,1,0)&(0,3,1,0)\\[2pt]
\text{scope}&uv&vw&uw\\\hline
\text{table}&(1,0,0,5)&(1,0,0,3)&(1,0,0,5)
\end{array}
\]
Minimizing the sum of these nine cells over the eight hidden assignments
at each visible row gives $(3,5,5,3,5,3,3,5)$ in lexicographic order.
Every face margin is four. All nine mixed differences are nonzero.
The central bag $\{u,v,w\}$ with attached bags $\{a,u,v\}$,
$\{b,v,w\}$ and $\{c,u,w\}$ proves width two. This is an integer witness
with three hidden variables and nine genuine scopes.
\end{proof}

\section{Rigidity of the original equality graph}\label{rg:section-rigidity}

\begin{theorem}[Nine-scope graph rigidity]\label{rg:main}
Under the hypotheses of Theorem~\ref{rg:lower}, suppose there are exactly
nine genuine scopes. After minimizing isolated hidden variables into the
retained baseline, the \emph{original genuine graph} is the three-hidden
Sun. No suppression of degree-one or degree-two hidden vertices is part of
the conclusion; such vertices cannot occur. The statement also applies to
a presentation with exactly nine aggregate displayed pair scopes: strictness
forces every displayed pair to be genuine.
\end{theorem}

\begin{proof}[Proof for nonnegative rational cells]
By the nine-scope lower bound, every nonisolated hidden vertex has degree
at least three: exact elimination of a lower-degree one would reduce the
scope count. Every boundary has degree at least two, by the leaf-copy
argument above. There is no boundary pair. Thus
\[
 3\leq h,\qquad 3h+6\leq18,
\]
and $h$ is three or four. If $h=3$, Lemma~\ref{rg:three-sun} is precisely
the conclusion. It remains to exclude $h=4$.

First note two further consequences of minimal scope. For \emph{any}
chosen four even optimizers, no nonisolated hidden column is constant,
since fixing it would remove an incident scope while retaining strictness.
Nor can such a column equal a literal of an \emph{actually adjacent}
boundary: contraction of that actual edge would have the same effect.
These assertions concern selected columns and require no optimizer
uniqueness. They do not forbid a nonlocal copy relation across a missing
edge.

At $h=4$, equality holds in the degree bound: every hidden degree is three
and every boundary degree is two. Thus there are six boundary--hidden and
three hidden--hidden edges. A simple four-vertex graph with three edges is
a path, a claw, or a triangle plus an isolated vertex. In the claw case,
the hidden center's degree budget is exhausted; its three leaves each
need two boundary incidences. The three degree-two boundary ears must
therefore occupy the three different leaf pairs. Suppressing those ears
by actual edge contractions gives $K_4$. In the triangle-plus-isolated
case, each triangle vertex needs one boundary incidence and the fourth
hidden vertex needs three. The boundary ears join the fourth vertex once
to each triangle vertex; suppression again gives $K_4$. Neither case has
width two.

The hidden graph is consequently a path $u-v-w-z$. Regard each boundary
ear as an edge between its two hidden neighbors, allowing parallel edges.
This loopless attachment multigraph has degree sequence $(2,1,1,2)$ in
the displayed path order. It must contain $uz$: without this edge the
four endpoint incidences at $u,z$ would require four incidences at $v,w$,
which together have capacity two. Delete one $uz$ from the multiset.
Every remaining degree is one, so the two remaining edges form a perfect
matching. Exactly three attachment multisets are possible:
\begin{equation}\label{rg:path-multisets}
 \{uv,uz,wz\},\qquad \{uw,uz,vz\},\qquad \{uz,uz,vw\}.
\end{equation}
In the second, suppressing the ears fills the complement of the hidden
path and gives $K_4$. The third is excluded by the duplicate-ear lemma.
Only the first remains. Name its boundaries
\[
 a:\{u,v\},\qquad b:\{u,z\},\qquad c:\{w,z\}.
\]
These are actual genuine edges; the only actual hidden edges are
$uv,vw,wz$.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(195,115)(0,-35)
\qbezier(20,20)(45,20)(70,20)
\qbezier(70,20)(95,20)(120,20)
\qbezier(120,20)(145,20)(170,20)
\qbezier(45,60)(32.5,40)(20,20)
\qbezier(45,60)(57.5,40)(70,20)
\qbezier(145,60)(132.5,40)(120,20)
\qbezier(145,60)(157.5,40)(170,20)
\qbezier(95,-20)(57.5,0)(20,20)
\qbezier(95,-20)(132.5,0)(170,20)
\put(20,20){\circle*{4}}\put(70,20){\circle*{4}}
\put(120,20){\circle*{4}}\put(170,20){\circle*{4}}
\put(45,60){\circle*{4}}\put(145,60){\circle*{4}}
\put(95,-20){\circle*{4}}
\put(20,10){\makebox(0,0){$u$}}\put(70,10){\makebox(0,0){$v$}}
\put(120,10){\makebox(0,0){$w$}}\put(170,10){\makebox(0,0){$z$}}
\put(45,70){\makebox(0,0){$a$}}\put(145,70){\makebox(0,0){$c$}}
\put(95,-30){\makebox(0,0){$b$}}
\end{picture}
\caption{The final four-hidden alternative in the nine-scope proof.
The hidden path is $u-v-w-z$; the boundary ears occupy $uv$, $uz$
and $wz$. The following two disagreement comparisons exclude this graph.}
\end{figure}

Index the even rows in $a,b,c$ order by $r_0=000,r_1=011,r_2=101,r_3=110$.
On pairs $(r_0,r_2)$ and $(r_1,r_3)$, boundaries $a,c$ change and $b$ is
fixed. They must lie in one disagreement component. With $b$ absent from
that graph, any path from $a$ to $c$ must cross the hidden edge $vw$.
Hence both $v,w$ flip on both row pairs. A binary column with these two
flips is balanced and equals a signed literal of $a$ or of $c$.
The $a$ choice for $v$ is a forbidden adjacent copy. Thus $v$ equals a
signed literal of $c$ on the selected rows. This is across a missing edge;
we \emph{do not} contract it.

On pairs $(r_0,r_3)$ and $(r_1,r_2)$, boundaries $a,b$ change and $c$ is
fixed. The column relation just proved makes $v$ fixed. If $u$ were fixed
on either pair, $a$, whose only neighbors are $u,v$, would be an isolated
disagreement vertex, contrary to exchange. Thus $u$ flips on both pairs.
Its column is a signed literal of $a$ or of $b$. Both are actual neighbors
of $u$, giving a forbidden adjacent copy in either case. This excludes
the final four-hidden topology and proves the original-graph assertion.

Finally, if nine aggregate displayed pair scopes included a separable
one, the exact unary/constant splitting would leave at most eight genuine
scopes, contrary to Theorem~\ref{rg:lower}. Thus in the stated equality
case there is no distinction between displayed aggregate and genuine
edges.
\end{proof}

\begin{proof}[Signed-real extension of Theorems~\ref{rg:lower} and
\ref{rg:main}]
For signed rational cells add a uniform constant to each primitive table
to make it nonnegative, including the unary and nullary tables. The
response gains one common constant. All six face margins and all pair
mixed differences are unchanged. Thus the graph and strictness are
unchanged, and the proved rational results apply.

For finite nonnegative real cells, first normalize the genuine graph.
Let $M\geq1$ be the number of retained primitive tables and let
$g=\min_{i,b}\gamma_{i,b}>0$. Approximate each cell by a nonnegative
rational within $\eta$. Every complete energy and therefore every boundary
minimum changes by at most $M\eta$. A face margin changes by at most
$4M\eta$; take $4M\eta<g$. For the equality-graph assertion also require
$4\eta$ to be smaller than the least absolute nonzero mixed difference
of the finitely many genuine pair tables. All original genuine edges
then remain genuine, no new edge is added, and the rational presentation
has exactly the same graph and hidden vertices. Applying the rational
graph theorem proves the assertion for this same real graph. The scope
and hidden-count lower bounds require only the first strictness tolerance.
Finally, shift arbitrary finite signed real tables to nonnegative ones as
above. These arguments transfer graph assertions, not the behavior of
individual minimizers. The latter is proved directly over the reals next.
\end{proof}

\section{Preferred optimizers on the literal Sun}\label{rg:section-claw}

For this section use natural incidence labels: the boundaries are
$x_1,x_2,x_3$, hidden variables are $z_1,z_2,z_3$, the hidden triangle is
complete, and $x_i$ is adjacent precisely to $z_j,z_k$, where
$\{i,j,k\}=\{1,2,3\}$. In the preceding literal witness this is
\[
 (x_1,x_2,x_3)=(a,b,c),\qquad (z_1,z_2,z_3)=(w,u,v).
\]
Each table may have arbitrary finite signed real cells. Pack every unary
into an incident pair table and the constant into any one table. This
retains the full energy and all minimizers. No width, nonnegativity,
rationality or optimal-resource premise is needed for the result on this
fixed literal graph.

Let $\tau_i$ be the even row that flips the two coordinates other than $i$.
Translation by $\tau_i$ pairs the four elements of $E$ into the matching
$M_i$ of rows with equal $i$th coordinate. For example, the matchings can be written explicitly as
\[
\begin{array}{c|c|c}
 i&\tau_i&M_i\\ \hline
 1&011&\{000,011\},\ \{101,110\}\\
 2&101&\{000,101\},\ \{011,110\}\\
 3&110&\{000,110\},\ \{011,101\}
\end{array}
\]
A unit vector flips one coordinate; $\tau_i$ flips the other two.
The same unit-vector notation acts on the boundary cube in expressions
such as $e+\mathbf e_i$ and on the hidden cube in
$B(r)+\mathbf e_i$; its argument specifies which cube is intended.

The three nonzero translations
satisfy $\tau_1+\tau_2+\tau_3=0$. Addition of Boolean rows, states and
scalar column values in this section is modulo two.

\begin{theorem}[Naturally labelled claw and uniqueness]\label{rg:claw}
If the literal Sun response has strict even faces, each even row has a
unique full hidden optimizer. There are $r\in E$ and $h\in\{0,1\}^3$ such
that their optimizers $B(e)$ satisfy
\begin{equation}\label{rg:natural-claw}
 B(r)=h,\qquad B(r+\tau_i)=h+\mathbf e_i\quad(i=1,2,3),
\end{equation}
where $\mathbf e_i$ flips hidden coordinate $i$. Thus the preferred-row
optimizers are a cube claw, with its labels fixed by the Sun incidence.
\end{theorem}

The next three subsections prove the theorem. One-face exchange first
restricts the possible hidden columns. The middle subsection classifies
the even-weight alternatives into two structural families, for which
triangle-cell multisets cancel. Total exchange then forces odd-weight
columns and the naturally labelled claw.

\subsection{One-face exchange}

Choose an optimizer $B(e)$ at each even row, with no uniqueness assumption,
and write $f_i(e)=B_i(e)$. We claim
\begin{equation}\label{rg:L}
 f_i(e)=f_i(e+\tau_i)\quad\Longrightarrow\quad
 f_j(e)\ne f_j(e+\tau_i)\quad(j\ne i).
\end{equation}
Indeed set $e'=e+\tau_i$, and let $\{i,j,k\}=\{1,2,3\}$. If $f_i$ agrees
on the pair and at least one of $f_j,f_k$ agrees as well, put
$o=e+\mathbf e_k$ and $o'=e+\mathbf e_j$. Assign their hidden coordinates,
in order $i,j,k$, by
\[
 z(o)=(f_i(e),f_j(e'),f_k(e)),\qquad
 z(o')=(f_i(e),f_j(e),f_k(e')).
\]
The two odd configurations use exactly the same spoke-cell multisets as
the even configurations. The hidden coordinate $z_i$ is common, so the
same holds for the two triangle edges incident to it. On the last triangle
edge, the crossed pairs
$(f_j(e'),f_k(e))$, $(f_j(e),f_k(e'))$ have the same multiset as the
uncrossed pairs if either coordinate agrees. The full energy sums are
identical, giving a nonpositive face margin and proving
\eqref{rg:L}.

\subsection{The remaining column alternatives, by hand}

A Boolean function on four rows has even weight precisely when it is
constant or balanced. A balanced function has a unique constant matching
$M_s$: its two zero rows and two one rows are that matching's edges.
Equivalently,
\begin{equation}\label{rg:character}
 f(e)=c+e_s\pmod2
\end{equation}
for a unique $s$ and bit $c$. It flips along both other matchings.
A function flipping on both pairs of any matching is balanced. We use
also the immediate consequence of \eqref{rg:L} that if $f_j$ is constant
along $\tau_i$ and $j\ne i$, then $f_i$ flips along $\tau_i$.

We now classify every triple satisfying \eqref{rg:L} that has at least
one even-weight column. There are only the following two structural
families:
\begin{enumerate}
\item A \emph{crossed pair}: for some distinct $i,j$,
$f_i(e)=c_i+e_j$ and $f_j(e)=c_j+e_i$; the third column is arbitrary.
\item Three characters $f_i(e)=c_i+e_{\sigma(i)}$, where $\sigma$ is the
identity or a three-cycle.
\end{enumerate}
Here is an exhaustive argument, rather than a list of banks. If $f_i$ is
constant, \eqref{rg:L} forces both other columns to flip along $\tau_i$,
so they are balanced. Because the constant $f_i$ is also constant along
$\tau_j$ and $\tau_k$, those columns flip along their own matchings as
well. Their only possible constant matchings are consequently $M_k$ and
$M_j$, respectively: they form a crossed pair.

Otherwise choose a balanced $f_i$ and let $s$ be its constant-matching
index. If $s=i$, \eqref{rg:L} makes $f_j,f_k$ flip along $\tau_i$;
their constant matchings belong to $\{M_j,M_k\}$. If $f_j$ has matching
$M_j$, applying \eqref{rg:L} at $j$ forces $f_k$ to have $M_k$, giving
the identity. If $f_j$ has $M_k$, $f_k$ cannot also have $M_k$, since
\eqref{rg:L} at $k$ would fail. It has $M_j$, giving a crossed pair.
If instead $s=j\ne i$, the preceding immediate consequence forces
$f_j$ to flip along $\tau_j$. Its constant matching is $M_i$ or $M_k$.
The former gives a crossed pair. In the latter case $f_k$ flips along
$\tau_k$ and has constant matching $M_i$ or $M_j$. These give respectively
the three-cycle or a crossed pair. All even-weight possibilities have
been exhausted.

For each of these families, and every distinct $i,j$ with $k$ remaining,
we have the ordered-pair multiset identity
\begin{equation}\label{rg:triangle-cancel}
 \bigl\{(f_i(e),f_j(e+\tau_k)):e\in E\bigr\}
 =\bigl\{(f_i(e),f_j(e)):e\in E\bigr\}.
\end{equation}
Two simple facts prove it. If one column is invariant along $\tau_k$,
the identity follows either immediately or by reindexing $e$.
If two balanced columns have different constant matchings, their joint
values contain each ordered binary pair once. Translating one column
leaves it unchanged or complements it by \eqref{rg:character}, preserving
that uniform multiset. In a crossed pair $i,j$, the edges $i,k$ and $j,k$
use the first fact, because $f_i$ is invariant along $\tau_j$ and $f_j$
along $\tau_i$; the edge $i,j$ uses the second fact. In the character
permutation family each pair uses the second fact. This proves all three
triangle identities without examining individual optimizer banks.

For comparison with a finite enumeration, the crossed family has
$3\cdot4\cdot16=192$ members: choose its unordered pair, two signs and
the arbitrary third column. Distinct crossed pairs cannot coexist,
because one balanced column would then have two different constant
matchings. The second family has $3\cdot8=24$ members and no crossed
pair. Thus this argument accounts symbolically for the former $216$
alternatives; that number is not used as a proof premise.

\subsection{Total exchange, claw alignment and uniqueness}

Suppose some $f_i$ has even weight. At every odd row $o$, assign
\begin{equation}\label{rg:odd-copy}
 z_i(o)=f_i(o+\mathbf e_i).
\end{equation}
The even row $o+\mathbf e_i$ agrees with $o$ on both boundary neighbors
of $z_i$. As $o$ ranges over $O$, these rows range bijectively over $E$,
so all spoke-cell sums cancel. For triangle edge $i,j$, put
$e=o+\mathbf e_i$. Its odd-row pair is
$(f_i(e),f_j(e+\mathbf e_i+\mathbf e_j))
=(f_i(e),f_j(e+\tau_k))$. Identity
\eqref{rg:triangle-cancel} cancels that triangle-cell sum as well.
Hence the four assigned odd energies sum to the four selected even
energies. Their minima give
\[
 0<S=\sum_O F-\sum_E F
 \leq\sum_O H(o,z(o))-\sum_E H(e,B(e))=0,
\]
a contradiction. Every column of \emph{every} selected bank therefore
has odd weight.

Complement hidden coordinates so that each column is the indicator of
a single exceptional row $s_i$. Complementation preserves
\eqref{rg:L}. The three exceptional rows are distinct: if $s_i=s_j$,
the pair of $M_i$ not containing that row would have both columns
constant, contrary to \eqref{rg:L}. Let $r$ be the fourth row. For each
$i$, the pair of $M_i$ not containing $s_i$ must contain both $s_j,s_k$,
since both indicator columns must flip there. The other pair is therefore
$\{s_i,r\}$, which says $s_i=r+\tau_i$. In this gauge
$B(r)=000$ and $B(r+\tau_i)=\mathbf e_i$. Undoing the hidden complements
gives \eqref{rg:natural-claw}.

Finally suppose one even row had two distinct minimizing hidden states.
Fix minimizers at the other three even rows and substitute these two
choices in turn. Both banks must have odd weight in every column. Any
coordinate on which the two states differ changes the parity of that
column, an impossibility. This proves uniqueness and completes the proof
of Theorem~\ref{rg:claw} directly for finite signed real cells.

\begin{corollary}[Optimizer rigidity at the resource optimum]\label{rg:optimizer-cor}
Under Theorem~\ref{rg:main}, remove isolated hidden variables by exact
minimization. Each of the four preferred rows then has one full hidden
optimizer, and those optimizers form the naturally labelled claw
\eqref{rg:natural-claw}. Every one of the nine aggregate interactions is
nonzero. These statements hold for finite signed real cells.
\end{corollary}
\begin{proof}
The graph theorem gives the literal Sun. Absorb unaries and the constant
into incident tables and apply Theorem~\ref{rg:claw}. Nonzero interactions
are part of the genuine graph conclusion; equivalently, removing a
separable aggregate would contradict the eight-scope obstruction.
\end{proof}

No conclusion asserts uniqueness at odd rows, uniqueness of the factor
tables or their additive gauges, or a common center across different
presentations of the same response. An isolated hidden variable may have
tied unary minima; this is why its removal precedes the full-hidden
uniqueness assertion. The signed-real graph transfer and the signed-real
optimizer theorem have distinct proofs: continuity is used only to
transfer strict graph properties, never to infer uniqueness of minimizers.

\section{Synthesis from a supplied source decomposition}\label{alg:section}
The separator dynamic program uses standard variable-elimination
methodology~\cite{dechter}. The contribution here is its combination with
the fixed-size exact constructor, together with the explicit resource
and bit-length bounds below.

The earlier interface-replacement proof gives the finite kernel directly. For the
sharp general output we use a simpler software architecture: compute all
eight response values by separator dynamic programming, then apply the
table constructor of Section~\ref{dc:section}. This separates source-graph
validation from the constant-size synthesis problem.

\begin{theorem}[Exact supplied-decomposition algorithm]\label{alg:sharp}
Given a finite nonnegative rational pairwise Boolean source and a valid
ordinary tree decomposition of its genuine graph with bags of size at most
three, one can construct a width-two realization of its full ternary
response with at most three hidden bits and nine scopes. The construction
preserves the observable grid and has cells in $[0,\max F]$. A zero response
produces zero cells. The decomposition may have redundant, duplicate or
empty bags. No promise that its bag count is linear in the source vertex
count is required.
\end{theorem}
\begin{proof}
Normalize as in Lemma~\ref{foundation:normalization}. Let $D$ be a common
denominator of the raw factor cells and scale the normalized factors to
nonnegative integers. Root the supplied bag tree. Assign each factor to one
bag containing its support, using the first such bag in the input order;
assign constants to the root. Each bag has at most three singleton and
three pair supports, so indexing those supports suffices to find an owner.
Every factor has exactly one owner.

Fix one of the eight boundary assignments $x$. For a bag $B_t$ with parent
$B_p$, put $S_t=B_t\cap B_p$. Its message $M_t(s)$ is the minimum of the
sum of factors owned in its subtree among assignments with separator $s$
and with all encountered boundary variables fixed to $x$. The value is
infeasible if no such assignment exists. For each of the at most eight
assignments $u$ to $B_t$ consistent with $x$, compute its owned local cost
plus $\sum_{v\text{ child of }t}M_v(u|_{S_v})$, and minimize over assignments
with the required separator value. A leaf is the same recurrence with an
empty sum.

Running intersection implies that distinct child subtrees meet only in
the parent bag and have no unowned interaction across them. Thus, after a
bag assignment is fixed, child minimizations are independent. Induction
from leaves proves the stated message invariant. At the root it gives
the exact scaled response. Repeating for all eight $x$ obtains integer
numerators $R_x=DF(x)$ without enumerating all hidden assignments.
The infeasibility marker is logical, not a large numeric penalty.

If some $R_x$ is positive, compute $g=\gcd_x R_x$ and send $Z_x=R_x/g$
to the integer-grid table constructor. Theorem~\ref{dc:main} applies
because the computed table is the response of the supplied width-two
source. Multiply every constructed cell by $g/D$. The resulting observable
unit is the rational $g/D$, which need not be the reciprocal of an integer.
The cap and exactness follow from that theorem. When every $R_x=0$, use
its zero branch without dividing by zero. All factors are finite, so every
boundary assignment has a full extension and the eight final values are
finite.
\end{proof}

\subsection{Operation counts and bit lengths}
We give a bit-operation bound for the implemented sharp pipeline on valid
inputs. This is a direct analysis of the algorithm, rather than an
inference from its running times. Addition, comparison and copying of
$t$-bit integers cost $O(t)$; elementary multiplication and division cost
$O(t^2)$. The bounds below are conservative and are not asserted optimal.
They concern computation with the supplied decomposition, not recognition
of treewidth or minimization of the output's resources for each input.

Let $n,m,b$ denote the numbers of declared vertices, raw factors and
supplied bags, and let $r\le4m$ count raw table cells. Set
\[
 Q=n+m+b+2,\qquad \ell=\lceil\log_2(Q+1)\rceil.
\]
Let $H\ge1$ bound the bit lengths of signed integer vertex labels, and let
$L\ge1$ bound the lengths of input cost numerators and denominators before
reduction. For a finite decimal, use its numerator over a power of ten
before reduction. Include an explicit common denominator in $L$ when one
is supplied. Write $d=\operatorname{bitlength}(D)$ for the common
denominator retained by the pipeline, and put
\[
 K=d+L+\ell+3.
\]
With implicit denominators, $D$ is their least common multiple, including
the denominators of unused off-diagonal loop cells. Since an LCM is at
most the product of its arguments, $d\le rL+1$. Each intermediate LCM
divides $D$. An explicit compatible denominator is retained unchanged;
in that format $d\le L$.

\paragraph{The size of the costs.}
After scaling to denominator $D$, each raw cell has $O(d+L)$ bits. Let
$W$ be the sum of the maxima of the raw scaled factor tables. Then
$W<m2^{d+L}$ when $m>0$, so $W$ has $O(K)$ bits; $W=0$ causes no
exception. The same $W$ bounds the sum of the normalized factor maxima.
Indeed, aggregating tables gives $\max(T+U)\le\max T+\max U$, restricting
a loop to its diagonal cannot increase its maximum, and a separable
nonnegative table split by row minima has the form
\[
 T(i,j)=\rho(i)+\sigma(j),\qquad
 \rho,\sigma\ge0,\qquad \max\rho+\max\sigma=\max T.
\]
Normalization creates at most $2m$ factors. Each is owned by one bag.
Every finite local cost, partial sum and message therefore belongs to
$[0,W]$: it sums, or minimizes sums of, a subset of nonnegative factors,
without repeated ownership. Thus the evaluator uses $O(K)$-bit costs,
including during its intermediate additions.

\paragraph{Scaling and dynamic programming.}
Euclid's algorithm takes $O(K)$ divisions on $O(K)$-bit operands: in every
two steps the larger remainder decreases by at least a factor of two.
Charging $O(K^2)$ per division gives the sufficient bound $O(K^3)$ per
gcd, rational reduction or common-denominator step. There are $O(r+1)$
such input operations. Computing the gcd of the eight response
numerators, dividing by it when positive, and rescaling the output
require only a constant number of further operations of this kind.
The zero response uses its separate branch, without division by zero.

Preparing local costs once takes at most $16m$ integer additions:
there are at most $2m$ normalized factors and eight states per bag.
Across eight boundary passes, there are at most $64b$ candidate bag
assignments, $64(b-1)$ child-message additions and $64b$ finite-minimum
comparisons. These operations cost $O((m+b)K)$. Duplicate bags are
permitted, so $b$ is retained as a parameter; even a size-three separator
has only eight states. The tree traversal is iterative.

\paragraph{Structural work and labels.}
Validation and ownership use $O(Q)$ bounded-size set or dictionary
operations. Each bag has at most three labels. Coverage is checked by
indexing its singleton and pair supports. For running intersection,
the bags containing a fixed vertex induce a forest in the supplied
tree. They are connected exactly when their induced edge count equals
their occurrence count minus one. Counting occurrences and intersections
of adjacent bags therefore suffices.

For arbitrary integer labels we allow adversarial hash collisions.
One operation may inspect $O(Q)$ keys, each containing a bounded number
of labels or indices of $O(H+\ell)$ bits. Sorting, support lookup and
validation are consequently covered by $O(Q^2(H+\ell))$ bit operations.
Fresh hidden labels are found by testing successive nonnegative integers
from zero. At most $n+3$ tests are needed to obtain the at most three new
labels, regardless of the largest original label. Their lengths are
$O(\ell)$, and the same bookkeeping bound applies.

\paragraph{The fixed-size constructor.}
The table constructor receives integer response values after removal of
their common gcd. Its nonswitching route has at most twelve cycle-peeling
iterations. Its strict route tries at most four centers and eight branch
choices per center. Each flow graph has eight vertices and twelve forward
arcs, or at most twenty-four directed residual arcs. Capacities, lower
bounds and totals have $O(K)$ bits. Starting with integer values, the
grid route uses only additions, subtractions, comparisons and minima;
it calls the integer-grid flow directly, without proportional rational
interpolation.

For completeness, its augmentation count is independent of the values
of the capacities. Breadth-first search chooses a shortest residual path.
After augmentation, distances from the source cannot decrease: surviving
arcs obey the old distance inequalities, and each newly available reverse
arc runs backwards along the chosen shortest path and obeys them too.
If an arc $(u,v)$ is saturated on such a path, its distances satisfy
$\operatorname{dist}(v)=\operatorname{dist}(u)+1$. Before it can be
saturated again, its reverse must be used. At that later use,
$\operatorname{dist}(u)=\operatorname{dist}(v)+1$, so the distance of
$u$ has increased by at least two. A reachable distance is at most seven.
Each directed arc can therefore be saturated on a chosen path only a
bounded number of times. Every augmentation saturates an arc, so the
number of augmentations is bounded by the fixed graph size, rather than
by the capacities. The remaining column fills take three steps.

All other table formulas, grid checks and literal output verification
have fixed size; the latter uses at most six Boolean variables and nine
factors. A fixed number of exact rational operations on $O(K)$-bit input
has $O(K)$-bit intermediate operands, with constants independent of the
source size. Even charging $O(K^3)$ per operation puts the constructor
inside the scaling term above. We obtain the semantic bit bound
\begin{equation}\label{alg:bit-bound}
 O\big((r+1)K^3+(m+b)K+Q^2(H+\ell)\big).
\end{equation}

\paragraph{Storage and textual input.}
The core numeric and graph workspace uses $O(Q(K+H+\ell))$ bits:
there are $O(Q)$ records, with a bounded number of labels, indices or
$O(K)$-bit costs per record, and at most eight message values per bag.
The output has constant vertex and factor counts but
$O(K+H+\ell)$ encoding length. In particular, the cell cap bounds each
rescaled output numerator by the largest response numerator.

The command-line interface also retains input text and may retain
irrelevant JSON metadata. For a text input of $S$ characters, charge
$O(S)$ additional storage, giving
$O(S+Q(K+H+\ell))$ for the complete text-facing computation. The core
storage bound does not store arbitrarily long ignored text for free.
The interface accepts exact integers, fractions and finite decimals.
Its chunked decimal codec avoids the runtime's default large-decimal
integer-conversion ceiling. Parsing or formatting a $t$-digit integer
costs $O(t^2)$ by repeated operations with a fixed decimal base; the sum
of these squared token lengths is at most $S^2$. A finite decimal's
power-of-ten denominator has the same elementary bound. A conservative
additional text conversion and scanning cost is $O(S^2+H^2)$; rational
gcd reductions are already charged in \eqref{alg:bit-bound}. This
textual allowance is separate from the semantic bound. The software
rejects malformed sources and invalid supplied decompositions. The
support report records finite validation and regression tests separately
from the proof of these complexity bounds.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\subsection{Mathematical scope and extensions}
The main synthesis theorem concerns finite nonnegative rational unary and
binary costs, Boolean hidden variables, three ordered boundary variables,
and ordinary width at most two. It preserves absolute values and any
rational additive grid containing the response. A compactness corollary
gives existence for finite nonnegative real inputs; no arbitrary-real
executable or real additive-grid algorithm is claimed. The resource
obstruction and equality graph allow finite signed real costs, with the
precise strict-face hypothesis. They charge genuine unordered pairs after
aggregation, while unaries and constants are free.

Strictness matters. At a zero face margin the exchange contradiction can
disappear, so neither the equality graph nor unique preferred optimizers
are asserted there. The preferred rows have one parity; odd rows may have
several optimizers. The rigidity conclusion classifies a given graph at
the minimum scope count, not every response-equivalent presentation of
larger size. Auxiliary domain size, larger boundary sets, width three,
and fixed-cell perturbation questions require separate arguments.

The compatible five-scope result remains useful even though the general
ceiling is nine. A local replacement is exact for every separator
assignment, so it may be substituted into an exterior energy sharing
only those boundary variables: minimizing the interior first preserves
the exterior optimization. Width preservation additionally requires the
specified compatible interface. Equality of the boundary table alone
does not grant arbitrary width-preserving gluing. Quantitative compression
capacities and weighted internal Sun stability are complementary work,
not premises of this paper.

\paragraph{Why ordinary width two is essential.}
The lower bound and the original-graph conclusion both fail at width three.
For a first example, take one hidden variable $z$ adjacent to $a,b,c$,
and also include the three visible pairs. Give each visible pair the
table $(1,0,0,1)$ and each spoke, ordered as $(a,z)$, $(b,z)$ or $(c,z)$,
the table $(0,1,2,0)$. In cell order $00,01,10,11$, these nonnegative
integer tables give
\[
 F=(3,3,3,2,3,2,2,3),\qquad
 (\gamma_{a,0},\gamma_{a,1},\gamma_{b,0},\gamma_{b,1},
 \gamma_{c,0},\gamma_{c,1})=(1,2,1,2,1,2).
\]
Thus strict even faces occur with one hidden variable and six genuine
scopes. The graph is $K_4$.

For rigidity, take the hidden path $u-v-w-z$ with boundary neighborhoods
$a:\{u,w\}$, $b:\{u,z\}$ and $c:\{v,z\}$. Specify its tables by
\[
\begin{array}{c|c@{\qquad}c|c}
\text{scope}&\text{cells}&\text{scope}&\text{cells}\\ \hline
uv&(0,0,0,1)&vw&(0,0,1,0)\\
wz&(0,0,0,1)&au&(0,1,1,1)\\
aw&(0,1,2,1)&bu&(0,1,1,1)\\
bz&(0,1,1,1)&cv&(0,1,1,1)\\
cz&(0,0,1,0)&U_u,U_v&(1,0)\text{ each}.
\end{array}
\]
All nine pairs are genuine. Direct minimization over the sixteen hidden
states gives
\[
 F=(2,4,4,5,4,5,5,7),
\]
whose six face margins are all one.
The disjoint connected sets $\{u\},\{v\},\{a,w\},\{b,c,z\}$ form a
$K_4$ minor. Eliminating $a,b,c,u,v,w,z$ in this order gives width three,
so this is a width-three nine-scope presentation that is not a Sun.
An independent exact check accompanies the supporting verification report.
These examples explain the scope boundary; they do not replace the general
width-two arguments.

\subsection{Proof coverage and trust base}
The universal arguments are printed here: local nonnegative allocation,
interface induction, the finite kernel restriction, integral flow transfer,
resource obstruction, equality-graph analysis and the literal-Sun claw
proof. Finite case reductions are displayed with their logical
completeness arguments. No unshipped graph census, general width-two
observable classification, LP certificate catalogue or finite optimizer
enumeration is used as a premise of those arguments. Software examples
and rejection controls corroborate transcription and executable behavior;
they do not prove universal statements or asymptotic bounds.

The support contains the standalone source, exact constructor and source-DP
implementation, neutral claims/dependencies, representative examples,
reproduction commands and a Verification and Reproducibility Report.
That report identifies exact artifacts, verification coverage and review
exposure. Scoped AI reviews and exact checks are reported separately from
mathematical proof. The results remain AI-assisted candidates under
AIM-R v2.5 Accepted (19 October 2026)~\cite{barritz-aimr}. No human
mathematician has examined this work. The author has read it as a
non-specialist; this reading is not mathematical verification. There is no
completed proof-assistant formalization.

Human understandability is a separate requirement, not a consequence of
passing software checks. The supporting record assesses whether a suitably
prepared specialist can follow the argument and learn its central ideas
from the paper and linked support alone, without reverse-engineering
software. It distinguishes the fresh exposition audit, supplied only with
the proposed release package and neutral instructions, from earlier
source-aware AI reviews. The record identifies the supplied files, reviewer
exposure, findings and their disposition. These are prospective AI
assessments, not evidence of actual human understanding; the actual human
and AI roles are described in Section~\ref{sec:ai-assistance}.

\subsection{AI assistance and human role}\label{sec:ai-assistance}
AI systems materially assisted discovery, proof construction, implementation,
literature comparison, writing and checking. The human author directed the
research program and preparation and retains responsibility for release
decisions, corrections and the accuracy of the record. Personal technical
mastery or specialist validation by the author is not established by that
direction. The prospective assessment that a specialist can inspect this
paper is an AI assessment, not a report of an actual specialist reading.
The companion report states its basis and remaining assurance limits.

\paragraph{Tool and computational resource disclosure.}
OpenAI Codex/GPT systems materially assisted exploration, proof development
and revision, implementation, exact checking, literature comparison and
drafting. Anthropic Claude systems supplied separate whole-paper and
component reviews with independent test code; the fresh exposition audit
used a separate Codex/GPT context. The production source evaluator,
constructor and core replay checks use CPython with only its standard
library and exact integer and rational arithmetic. Historical LP/MILP
screens used SciPy/HiGHS; they are exploratory or corroborative records,
not premises of the universal proofs. The supporting Verification and
Reproducibility Report records the computational environment, resource
requirements, AI exposure and outputs, and dependencies of separate review
test suites.

\subsection{Reproducibility, rights and corrections}
The intended article is \texttt{RT\_COMPRESSION\_RIGIDITY\_20261020\_V7.pdf};
its associated material is
\texttt{RT\_COMPRESSION\_RIGIDITY\_20261020\_V7\_SUPPORT.zip}.
The support's \texttt{README.md} describes the quick, fuller and
source-decomposition routes and their dependencies. It also contains the
exact article PDF, editable standalone LaTeX and the versioned report.
The separate release record binds their bytes without a circular self-hash.
The article and support share the versioned Zenodo record
\href{https://doi.org/10.5281/zenodo.23502624}{10.5281/zenodo.23502624}.
The support's \texttt{README.md} links back to this article in that record.

Original material is offered under the author's CC0 reuse preference,
subject to separately identified third-party rights. Third-party articles
are cited by public links and are not redistributed in the support.
Comments and corrections can be sent through the approved public feedback
form, \href{https://tally.so/r/XxVr7O}{https://tally.so/r/XxVr7O}.
Repository publication does not constitute peer-review acceptance or
historical-priority certification.

\end{document}